\documentclass[11pt,a4paper]{article}
\usepackage{jheppub}
\usepackage{hyperref}
\usepackage{amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{tikz}
\makeatletter
\renewcommand{\@fpheader}{}
\makeatother
\renewcommand{\afterLogoSpace}{}
\renewcommand{\afterProceedingsSpace}{\vskip 12pt}
\renewcommand{\afterTitleSpace}{\vskip 15pt}
\renewcommand{\afterRuleSpace}{\vskip 12pt}
\renewcommand{\afterAuthorSpace}{\vskip 15pt}
\renewcommand{\afterAffiliationSpace}{}
\renewcommand{\afterEmailSpace}{}
\renewcommand{\afterAbstractSpace}{\vskip 13pt}
\renewcommand{\afterKeywordsSpace}{\vskip 13pt}
\renewcommand{\afterTocRuleSpace}{\clearpage}
\toccontinuoustrue
\hypersetup{
  colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,pdfborder={0 0 0},
  bookmarksdepth=2,
  pdftitle={Resonance and Jordan Blocks of Generalized Macdonald Operators},
  pdfauthor={Wentao Zeng},
  pdfkeywords={generalized Macdonald functions, spectral parameters, Jordan form, plane partitions, equivariant cohomology, quantum toroidal algebra}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\ar}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\A}{\mathcal A}
\newcommand{\emp}{\varnothing}
\newcommand{\one}{\mathbf 1}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\spanof}{span}
\allowdisplaybreaks[2]
\title{Resonance and Jordan Blocks of\\Generalized Macdonald Operators}
\author{Wentao Zeng}
\newcommand{\uu}{\boldsymbol u}
\newcommand{\vv}{\boldsymbol v}
\newcommand{\zz}{\boldsymbol z}
\newcommand{\cc}{\boldsymbol c}
\newcommand{\kk}{\mathbb K}
\newcommand{\ct}{\operatorname{CT}}
\newcommand{\Y}{\mathcal Y}
\newcommand{\TT}{\mathbb T}
\newcommand{\QQ}{\mathcal Q}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\gb}[2]{\genfrac[]{0pt}{}{#1}{#2}_z}
\newcommand{\B}{\mathcal B}
\newcommand{\J}{\mathcal J}
\newcommand{\T}{\mathcal T}
\newcommand{\mm}{\mathfrak m}
\newcommand{\oo}{\boldsymbol o}
\newcommand{\la}{\lambda}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\ord}{ord}
\abstract{For algebraically independent $q,t$ and arbitrary nonzero spectral weights, we identify the joint generalized eigenspaces of the Macdonald box moments on a tensor product of Fock spaces and their duals with two modules of polynomial tuples reduced at the origin. The modules are equivariant cohomology groups with supports on graded instanton varieties. The order of the factors determines the supports and can change the Jordan blocks. At equal weights the Hamiltonian minus its eigenvalue acts by a Lefschetz class on the fixed components studied by Buryak, so their known Poincar\'e polynomials give the block lengths. On a single lattice we determine the largest block in every degree when no two origins are strictly ordered in both coordinates, and in all sufficiently large degrees for any fixed origins and every order. A generating formula for the PBW coefficients involving only modes of absolute index one proves both normalization identities conjectured by Fukuda, Ohkubo and Shiraishi. We also prove Laurent integrality and bounds on the spectral exponents of all PBW coefficients.}
\begin{document}
\maketitle

\section{Introduction}

How does the generalized Macdonald eigenbasis degenerate when spectral weights become dependent? Put $r=t/q$ with $q,t$ algebraically independent. In degree one, three equal weights give one Jordan block of length three. With weights $(1,1,r^{-1})$, the repeated eigenvalue $1$ gives a block of length two. Moving the last layer to the middle splits that block into two eigenlines. The box weights record the eigenvalues and their multiplicities, but the order of the layers can decide how many eigenvectors survive.

The generalized Macdonald functions diagonalize a horizontal current of the quantum toroidal algebra at generic weights~\cite{FOS,BCS}. The Kac determinant detects singularities of the current bases~\cite{FOS,KacO}, and the $R$-matrix exchanges neighbouring factors where it is invertible~\cite{AwR,GN}. Translated box multiplicities group the terms of instanton recursions into families~\cite{SSB}. At a collision we need the action of all the commuting moments on the span that survives specialization. A change of eigenbasis with poles can preserve the generic spectrum while changing the lattice on which one takes this specialization.

For standard modules of quantum affine algebras, Young and Zegers related Jordan filtrations of $\ell$-weight spaces to $q,t$-characters in type $A_1$~\cite{YZ}. Zegers used graded quiver varieties and hard Lefschetz in simply laced types~\cite{Zeg}. Vanishing orders also enter the shuffle construction of $q,t$-characters for finite-dimensional quantum loop modules~\cite{NegQT}. Here the operators are the horizontal box moments on the full Fock tensor product. We determine the two lattices selected by its polynomial coordinates and their duals, including at intersections of spectral divisors. We then identify the moment action on these lattices using fixed loci in instanton moduli spaces~\cite{NYS,SmiF}.

The companion paper~\cite{Den} treats disjoint resonant pairs, minimal denominators and additive limits by an independent degeneration to Schur functions. We explain below how the local calculation in section~4 recovers the individual spectral pole orders and how the regularity argument of section~9 enters both problems. The case of multiplicatively dependent deformation parameters at positive rational slope is treated separately in~\cite{Slope}.

Put $s=t^{-1}$ and choose $\gamma$ with $\gamma^2=r$. We work over a field $\kk$ extending $\Q(q,t,\gamma)$. Fix $L\ge1$ and $n\ge0$. The tensor product of Fock spaces in degree $n$ consists of polynomials of weighted degree $n$ in the power sums $p_{a,k}$ of $L$ alphabets, with $\deg p_{a,k}=k$. With $\partial_{a,k}=\partial/\partial p_{a,k}$ the Hamiltonian is
\begin{align}
 V_a(x)&=\exp\left(\sum_{k\ge1}\frac{1-s^k}k
       \left(p_{a,k}+(1-r^k)\sum_{b<a}p_{b,k}\right)x^k\right)
       \exp\left(\sum_{k\ge1}(q^k-1)\partial_{a,k}x^{-k}\right),\notag\\
 H&=\sum_{a=1}^L u_a\frac{1-\ct_x V_a(x)}{(1-q)(1-s)} .
 \label{1.1}
\end{align}
For independent $\uu$ write $G_T$ for the monic generalized Macdonald function of a tuple $T=(\lambda^1,\ldots,\lambda^L)$ of total size $n$~\cite{FOS,BCS}. A box $v=(a,i,j)$ in row $i$, column $j$ of layer $a$ has weight $w_v=u_a q^{j-1}s^{i-1}$. Define the box moments by
\begin{equation}\label{1.2}
 H_pG_T=\left(\sum_{v\in T} w_v^p\right)G_T,\qquad H_1=H,\qquad p\ge1 .
\end{equation}
These matrices are polynomials in $\uu$. We give the argument in section~3.

Fix nonzero $U_a\in\kk$. Group them modulo $q^\Z s^\Z$ and write
\begin{equation}\label{1.3}
 U_a=\tau_g q^{l_a}s^{d_a},\qquad o_a=(l_a,d_a),\qquad
 u_a=U_a(1+z_a)
\end{equation}
with one representative $\tau_g$ for each group $g$. We call $o_a$ the origin of layer $a$. Write $x_v=U_a q^{j-1}s^{i-1}$. A fibre $\T$ is the set of all tuples with the same multiset of $x_v$. Within each group this specifies the multiplicities $m_{g,P}$ of translated positions $P=o_a+(j-1,i-1)$. Use only nonempty fibres. The corresponding joint generalized eigenspace at $\zz=0$ has eigenvalues $C_p=\sum_{v\in T}x_v^p$. If two fibres have the same $C_1$, take the direct sum of their block lists for $H$.

\subsection{The polynomial conditions}

Let $S=\kk[\zz]$ with $\deg z_a=1$ and $\mm=(z_1,\ldots,z_L)$. For each $a<b$ in the same group, hold all other partitions fixed in $\T$. The remaining labels form a cube. Its coordinates are the successive complete excursions from zero of the difference of two boundary heights. At the cut $k\in\Z$ the height of colour $a$ is
\begin{equation}\label{1.4}
 B_a(k)=d_a+\#\{i\ge1:\lambda^a_i-i+l_a-d_a\ge k\}.
\end{equation}
Read the cuts in decreasing order. Ignore steps where the difference stays constant. Each complete excursion can take either sign. The cube has one vertex if there are no complete excursions. We prove these assertions in section~2.

Write $o_a\ll o_b$ when both coordinates of $o_a$ are strictly smaller. A meeting means that the two heights are equal at some cut. On each cube set
\begin{equation}\label{1.5}
 \eps^+=\one_{\{o_a\ll o_b\text{ and a meeting occurs}\}},\qquad
 \eps^-=\one_{\{o_b\ll o_a\text{ and a meeting occurs}\}} .
\end{equation}
A single meeting counts even if the cube has dimension zero. For a face $F$ of dimension $j$, let $\partial_F f$ be the alternating sum of the values of $f$ at its vertices, using the $j$ free signs. Define
\begin{align}
 \B&=\{f\in S^\T:(z_b-z_a)^j\mid\partial_F f\},\notag\\
 \J^\pm&=\{f\in S^\T:(z_b-z_a)^{j+\eps^\pm}\mid\partial_F f\}.
 \label{1.6}
\end{align}
Impose the conditions on all the faces of all these cubes, including vertices and whole cubes. Then $\B$ is an algebra and $\J^\pm$ are ideals in it. On one cube the conditions for $\B$ are the rank-one fixed point congruences of H\"arterich~\cite{Har}. The extra powers in $\J^\pm$ depend on both the meeting and the order of the two layers. Different pairs impose their conditions on the same tuple. We use the transpose action of the moments on the dual space.

\begin{theorem}\label{1}
For any choice of nonzero weights $U_a$ the three modules in \eqref{1.6} are graded free over $S$ of rank $|\T|$. The joint generalized eigenspace at the specified weights and its dual, with their moment actions, are respectively
\begin{equation}\label{1.7}
 \J^-/\mm\J^-,\qquad \J^+/\mm\J^+ .
\end{equation}
On both modules $H_p$ acts by pointwise multiplication before reduction by the tuple
\begin{equation}\label{1.8}
 h_p(T)=\sum_{v=(a,i,j)\in T}x_v^p(1+z_a)^p .
\end{equation}
The classes of the $h_p$ generate $\B/\mm\B$. For $H-C_1$ the multiplier is the linear tuple $\ell(T)=\sum_{v=(a,i,j)\in T} x_v z_a$.
\end{theorem}

Reduction in \eqref{1.7} takes place in the indicated modules. Merely setting $\zz=0$ in their ambient polynomial ring can lose the whole space. For a direct computation put $J_d=(\J^+)_d$ and $J_{-1}=0$. If $R_k$ is the sum over $d\ge0$ of the ranks of
\begin{equation}\label{1.9}
 J_d\Big/\sum_a z_a J_{d-1}
 \ \xrightarrow{\ \ell^k\ }\
 J_{d+k}\Big/\sum_a z_a J_{d+k-1},
\end{equation}
then the number of blocks of length $k\ge1$ is $R_{k-1}-2R_k+R_{k+1}$. The degrees needed for these linear systems are given in theorem~\ref{11}.

\subsection{Equal spectral weights}

When the weights are all equal we can set them to one by rescaling. The plane partition indexing a fibre records the number of layers containing each site, without recording their colours.
Put $\pi_{xy}=\#\{a:\lambda^a_{y+1}>x\}$ for $x,y\ge0$. The array $\pi$ is a plane partition of height at most $L$. All tuples with this array have the same eigenvalue $C_\pi=\sum_{x,y}\pi_{xy}q^x s^y$, and the eigenvalue recovers the array. Let $k_{xy}=L-\pi_{xy}$ and $k_{-1,-1}=0$. Define
\begin{align}
 B_\pi(z)={}&\prod_{i\ge0}\gb{L-k_{i-1,i-1}}{k_{ii}-k_{i-1,i-1}}
 \prod_{x>y\ge0}\gb{k_{x,y+1}-k_{x-1,y}}{k_{xy}-k_{x-1,y}}
 \notag\\
 &\times\prod_{y>x\ge0}\gb{k_{x+1,y}-k_{x,y-1}}{k_{xy}-k_{x,y-1}}
 =\sum_{j=0}^{\delta} b_j z^j .
 \label{1.10}
\end{align}
Here $\gb{m}{k}=\prod_{i=1}^k(1-z^{m-k+i})/(1-z^i)$, almost all factors are one and $b_{-1}=0$.

The plane partitions, the varieties of subspaces below and the product \eqref{1.10} come from Buryak's calculation of fixed components of the framed sheaf moduli space~\cite{Bur}. Section~6 rewrites his product using a sequence of Grassmann bundles. To read off the Jordan blocks we identify the moment module with the cohomology ring and $H-C_\pi$ with multiplication by the class in \eqref{6.4}.

\begin{theorem}\label{2}
At $U_a=1$ for all $a$ the generalized eigenspace at $C_\pi$ has dimension $B_\pi(1)$. Its Jordan blocks for $H$ are
\begin{equation}\label{1.11}
 b_j-b_{j-1}\ \text{blocks of length}\ \delta+1-2j ,
 \qquad 0\le j\le\lfloor\delta/2\rfloor .
\end{equation}
The simultaneous eigenspace for all the box moments is one-dimensional. The algebra of the moments on the generalized eigenspace acts by its regular representation. It is isomorphic to the cohomology ring over $\kk$ of the variety of subspaces $K_{xy}\subset\C^L$ of dimensions $k_{xy}$ with $K_{xy}\subseteq K_{x+1,y},K_{x,y+1}$.
\end{theorem}

For a diagram with two adjacent columns of heights $2,1$ at $L=3$, the subspaces form a line in a plane in $\C^3$. The polynomial is $(1+z+z^2)(1+z)$. Six labels give blocks of lengths $4$ and $2$. The eigenspace of $H$ has dimension two. One common eigenline survives all the moments. In \eqref{1.10} the first product chooses the subspaces on the main diagonal, while the two remaining products fill the diagonals on either side.

\begin{corollary}\label{3}
Put $\rho_i=(L+1-2i)/2$. At $U_a=1$ for all $a$ the largest Jordan block in degree $n$ has length
\begin{equation}\label{1.12}
 1+\max\left\{\sum_{i=1}^L\rho_i c_i:
 \cc\in\Z^L,\quad \sum_i c_i=0,\quad \sum_i c_i^2\le 2n\right\}.
\end{equation}
For fixed $L\ge2$ this is $\sqrt{L(L^2-1)n/6}+O_L(1)$. For $L=2$ it is $1+\lfloor\sqrt n\rfloor$.
\end{corollary}

The corresponding class of translated arrays is obtained by taking one group in \eqref{1.3} and imposing
\begin{equation}\label{1.13}
 (l_a-l_b)(d_a-d_b)\le0\qquad\text{for all }a,b .
\end{equation}
Both exponents $\eps^\pm$ in \eqref{1.5} then vanish. We show in theorem~\ref{13} how the resulting regular representation gives a formula for every block by hard Lefschetz. For general origins theorem~\ref{11} identifies the two spaces with cohomology groups with supports. This determines the degree ranges in \eqref{1.9} even when hard Lefschetz does not apply.

\subsection{Three geometric weights}

The order effect persists with distinct weights. Use $A,B,C$ for the labels of weights $1,r,r^2$, in that order when writing the following tuples. One fibre is
\begin{equation}\label{1.14}
 T_0=(\emp,(2,2),(2,2)),\qquad T_1=((1),(2,1),(2,2)).
\end{equation}
Indeed the two translated squares have lower corners $(-1,-1)$ and $(-2,-2)$, with multiplicity two at $(-1,-1)$. The outer row and column and this multiplicity force the square of colour $C$. Only $(0,0)$ can change colour. The $A,B$ cube has dimension one. Colour $C$ meets $A$ only at $T_0$ and meets $B$ only at $T_1$, as follows from \eqref{1.4}.

Set $d=z_B-z_A$, $a=z_A-z_C$, $b=z_B-z_C$. Then $\B$ consists of pairs $(f_0,f_1)$ congruent modulo $d$. Its basis $(1,1),(0,d)$ gives one block of size two, since $\ell(T_1)-\ell(T_0)=-d$. In $\J^+$ the pair $A,B$ imposes an extra common factor $d$ precisely if $B$ precedes $A$. Remove that scalar factor, which leaves the module action unchanged. If $C$ comes last there is no further condition. If it comes first we require $a\mid f_0$ and $b\mid f_1$, giving $(a,b)\B$ since $a\equiv b\bmod d$ and $a$ is prime to $d$. Both orders of $A,B$ therefore give one block when $C$ is at either end.

If $C$ is in the middle only one of the two divisibilities applies. For $a\mid f_0$ a basis is $(a,a),(0,d)$, and for $b\mid f_1$ a basis is $(b,b),(d,0)$. Both generators have the same degree. The linear multiplier vanishes on reduction, giving two blocks of size one. This calculation concerns the unrestricted tensor product. In the nested plane partition representation~\cite{FJMM,Zen}, neither label in \eqref{1.14} is admissible.

Section~2 relates the two-colour calculation of~\cite{Den} to the orders of the Nekrasov factors for an arbitrary list of layers. In section~3 we extract the coefficients involving only modes of absolute index one from the factorized matrix element of~\cite{FOS}. Sections~4 and~5 identify the two lattices of values on integral eigenvectors and realize them as cohomology with supports. Section~6 treats the projective case, and section~7 gives block formulas sensitive to the layer order. Section~8 gives the exact maximum in every degree under \eqref{1.13} and an eventual formula for every fixed list of origins on one lattice. Section~9 proves Laurent integrality and bounds the spectral exponents of the PBW coefficients.

\section{Two-colour boundaries and spectral divisors}

Work in one group of \eqref{1.3} and put $A_a=l_a-d_a$. The marks of colour $a$ are the sites $\lambda^a_i-i+A_a$, including all zero rows. They occupy every sufficiently negative site, and $B_a(k)$ in \eqref{1.4} starts at $d_a$ and ends at $l_a-k$ for $k$ sufficiently negative.

For a pair with $U_b/U_a=q^h r^m$, the displacement is $(h-m,-m)$. After translating $o_a$ to zero, the two lists of marks are $\lambda^a_i-i$ and $\lambda^b_i-i+h$. The difference of heights goes from $m$ to $m-h$, exactly the walk used in~\cite{Den}. We repeat the excursion and meeting counts to keep track of the signs for both orders and to place the pair inside a fibre with several varying colours.

\begin{lemma}\label{4}
Within a group the translated multiplicities are equivalent to the multiset of heights at each cut. With all but two colours fixed the labels form the cube described after \eqref{1.4}. Flipping a sign moves a nonempty set of translated boxes between the two colours. These sets are disjoint for different signs.
\end{lemma}
\begin{proof}
On $x-y=k$ the translated boxes of colour $a$ occupy the integer interval
\begin{equation}\label{2.1}
 \max(d_a,l_a-k)\le y<B_a(k).
\end{equation}
This follows by writing the column as $i+k-A_a$ in row $i$. The lower endpoints are fixed. First differences of the multiplicities along the line therefore recover the multiset of upper endpoints, including the endpoints of empty intervals.

Fix all other colours. At each cut the sum and the absolute difference of the remaining two heights are fixed. Read only the sites carrying exactly one of the two marks. The difference changes there by $1$ or $-1$. At all other sites the common increment is prescribed by the sum. Before the first zero and after the last the signs are fixed by the endpoints. Between successive zeros either sign is possible. The new marks have the same two tails and the required totals. Indeed on $[-K,\infty)$ there must be $K+A_a$ marks of colour $a$ for $K$ large. A decreasing list of that many distinct sites with the filled tail adjoined gives a partition by subtracting the vacuum list $A_a-i$. The partition sizes have fixed sum, since the translated multiplicities have not changed. This proves the cube assertion. On an excursion the difference between the two upper endpoints in \eqref{2.1} describes the transferred boxes. At least one cut has positive absolute difference and distinct excursions use disjoint cuts.
\end{proof}

For later use, if $o_a\ll o_b$ with $o_b-o_a=(h,v)$, the two heights never meet precisely when
\begin{equation}\label{2.2}
 \lambda^a_{i+v-1}\le\lambda^b_i+h-1\quad(i\ge1).
\end{equation}
Indeed the number of $a$ marks above or at a cut must exceed the corresponding number for $b$ by at most $v-1$. Compare the $(i+v-1)$-st $a$ mark with the $i$-th $b$ mark. Thus at $U_a=r^{a-1}$ the absence of meetings for consecutive colours is exactly the nesting condition for a plane partition.

A complete excursion will always mean a nonconstant part of the reduced walk between successive visits to zero. We suppress the two constant tails, retaining the endpoint heights. In particular a meeting without an excursion imposes no binary choice.

Write $\Delta=z_b-z_a$ on a pair cube of dimension $e$. Use $\sigma_i=1$ for a positive excursion of $B_a-B_b$ and $\sigma_i=0$ for a negative one. Every function on the cube has a unique multilinear expansion in the $\sigma_i$. The coefficients are alternating sums on faces out of the origin. Hence the conditions for $\B$ on this cube alone give an algebra free over $S$ with basis
\begin{equation}\label{2.3}
 \prod_{i\in I}\Delta\sigma_i,\qquad I\subseteq\{1,\ldots,e\}.
\end{equation}
More precisely the algebra is the tensor product of the rings $S[y_i]/(y_i^2-\Delta y_i)$ with $y_i=\Delta\sigma_i$. This is the rank-one Bott--Samelson calculation~\cite{Har} with root $\Delta$. Indeed, if $c_I$ denotes the coefficient of $\prod_{i\in I}\sigma_i$, the alternating sum on a face with free set $F$ and fixed ones $A$ is $\pm\sum_{J\subseteq A}c_{F\cup J}$. Thus the congruences on faces through the origin give those on every face. For $\J^\pm$ multiply this module by $\Delta^{\eps^\pm}$. This proves the algebra and ideal assertions in \eqref{1.6}.

\subsection{Nekrasov factors and meetings}

For the Nekrasov factor of~\cite{FOS} put
\begin{align}
 N_{\lambda\mu}(w)&=
 \prod_{(i,j)\in\lambda}(1-wq^{\lambda_i-j}t^{\mu'_j-i+1})
 \prod_{(i,j)\in\mu}(1-wq^{j-\mu_i-1}t^{i-\lambda'_j}),\notag\\
 m_{ab}(T)&=\ord_{z_b-z_a} N_{\lambda^a\lambda^b}(q u_a/(t u_b)).
 \label{2.4}
\end{align}
The prime denotes transpose. For distinct groups put $m_{ab}=0$. Each vanishing factor in \eqref{2.4} contributes one. Write $e_+$ and $e_-$ for the numbers of positive and negative excursions on the cube.

\begin{lemma}\label{5}
For $a<b$ in one group,
\begin{equation}\label{2.5}
 m_{ab}=e_-+\eps^+,\qquad m_{ba}=e_++\eps^- .
\end{equation}
If $o_b-o_a=(h,v)$ with $h,v>0$, exactly $P_L(n-hv)$ tuples of degree $n$ have a meeting of these colours. Here $P_L(j)$ counts all $L$-tuples of size $j$ and vanishes for $j<0$.
\end{lemma}
\begin{proof}
Write $\lambda=\lambda^a$, $\mu=\lambda^b$ and initially allow arbitrary integers $h,v$. The walk starts at $-v$ and ends at $-h$. The vacancies of colour $b$ are $j-1-\mu'_j+A_b$ for $j\ge1$, with $\mu'_j$ marks above that vacancy. This is the usual row and column description of the boundary of a partition.

For $h>0$ only the first product in \eqref{2.4} contributes. The conditions $h=\lambda_i-j+1$, $v=i-\mu'_j$ identify an $a$ mark and a $b$ vacancy at one site where the walk rises to zero. Conversely such an arrival gives the vacancy index $j=\lambda_i+1-h\le\lambda_i$ and hence a box. These arrivals close the negative excursions, with one additional arrival if the walk starts strictly negative and meets zero. Since $h>0$, this last condition is precisely $\eps^+=1$. For $h\le0$ only the second product contributes. The conditions $h=j-\mu_i$, $v=\lambda'_j-i+1$ describe a $b$ mark and an $a$ vacancy at a step from zero to $-1$. The converse uses $j=\mu_i+h\le\mu_i$. Every such step starts a complete excursion since the final difference is nonnegative. This proves the first formula, and interchanging the two colours proves the second.

Let $h,v>0$. At the first cut where $B_a=B_b$, exchange the remaining tails below that cut, keeping $d_a,d_b$ fixed and exchanging $l_a,l_b$. The endpoint conditions in lemma~\ref{4} reconstruct the new partitions. The new walk starts negative and ends positive, so the operation is reversible on every tuple for the new origins. A mark list has size equal to the sum of its sites minus the sum of the vacuum sites, truncating both at $-K$ for $K$ sufficiently large. The occupied sum is unchanged. The two charges $A_a,A_b$ become $A_a+h,A_b-h$, so the vacuum sum increases by
\[
 \tfrac12\big((A_a+h)^2+(A_b-h)^2-A_a^2-A_b^2\big)=hv .
\]
The new size is $n-hv$, giving the count.
\end{proof}

On a cube the sum of $e_-$ over the vertices equals that of $e_+$ and is $e2^{e-1}$, with value zero at $e=0$. This is also the $\Delta$-order of the determinant of the evaluation of \eqref{2.3}. The extra terms in \eqref{2.5} account for the difference of two current determinants.

\section{The moments and the current bases}

Order the layer degrees by their tail sums. Every transfer in \eqref{1.1} strictly decreases a tail sum and increases none. The diagonal blocks are the ordinary one-layer Hamiltonians added with weights $u_a$. In the product of the ordinary monic Macdonald bases their eigenvalues are the sums in \eqref{1.2} for $p=1$~\cite{FOS,Mac}. These are distinct for independent $\uu$. Thus $G_T$ is uniquely specified by its leading product and lower layer degrees. The left eigenvectors have the opposite triangularity.

\subsection{Polynomial dependence on the weights}

We construct the moments from the one-box rules, which will also control changes of order. Write $\chi_{ij}=q^{j-1}s^{i-1}$, and set
\begin{align}
 g(z)&=\prod_{\xi\in\{q,s,r\}}\frac{1-\xi z}{1-\xi^{-1}z},\notag\\
 \Psi_\lambda(Z)&=\frac{1-r/Z}{1-1/Z}\prod_{b\in\lambda}g(Z/\chi_b),
 \qquad \Phi_T(Z)=\prod_a\Psi_{\lambda^a}(Z/u_a).
 \label{3.1}
\end{align}
Let $U=\sum_a p_{a,1}$ and $D=\sum_a r^{a-1}\partial_{a,1}$. By~\cite{BCS}, in the monic basis the addition coefficient of $U$ at a box in layer $a$ equals the ordinary $p_1$ coefficient times $\prod_{c>a}\Psi_{\lambda^c}(w_b/u_c)$. The reverse coefficient of $D$ is the ordinary $\partial_{p_1}$ coefficient times the product over $c<a$.

At an addition, the residue of $\Phi_T(Z)dZ/Z$ at $w_b$ is $1-r$ times the product of these two coefficients. In each layer cancellation along rows expresses $\Psi_\lambda$ as the product of $(1-r\chi_b/Z)/(1-\chi_b/Z)$ over addable corners and $(1-r^{-1}\chi_b/Z)/(1-\chi_b/Z)$ over removable ones. At an addable corner $(i,j)$ the factors from rows $h<i$ give the ordinary Pieri product
\[
 \prod_{h<i}\frac{(1-r y_h)(1-y_h/t)}{(1-y_h)(1-y_h/q)},
 \qquad y_h=q^{\lambda_h-j+1}t^{i-h}.
\]
The remaining factors, apart from the pole, give the transposed product with $q,s$ exchanged. This is the reverse coefficient by the ordinary dual Pieri rule~\cite{Mac}. Indeed, for $\beta_\lambda=\langle P_\lambda,P_\lambda\rangle_{q,t}^{-1}$ the ratio of the reverse and forward coefficients is $(1-t)\beta_\lambda/((1-q)\beta_{\lambda+b})$, and cancellation of the hook factors gives the transposed product. For a removal the residue changes sign by $g(1)=-1$.

The commutator $[D,(\ad H)^j U]$ is diagonal since in an off-diagonal transition the two orders of a removal and addition have the same added weight and $[D,U]$ is scalar. Partial fractions and the logarithm at infinity yield, for $j\ge1$,
\begin{align}
 (1-r)[D,(\ad H)^j U]G_T
    &=([Z^{-j}]\Phi_T(Z))G_T,\notag\\
 j[Z^{-j}]\log\Phi_T(Z)&=(1-r^j)\sum_a u_a^j
     +\sum_{\xi\in\{q,s,r\}}(\xi^j-\xi^{-j})\sum_{b\in T}w_b^j .
 \label{3.2}
\end{align}
Since $qsr=1$, the multiplier of the last sum is $(q^j-1)(s^j-1)(r^j-1)\ne0$. The operator series with constant term one and $Z^{-j}$ coefficient $(1-r)[D,(\ad H)^j U]$ has a formal logarithm with polynomial matrix coefficients in $\uu$. The second formula constructs the required $H_j$. Commutativity follows by polynomial continuation.

\subsection{PBW coefficients of the integral forms}

With the substitution of the Heisenberg modes
\[
 a^{(a)}_{-k}=\gamma^{(1-a)k}p_{a,k},\qquad
 a^{(a)}_k=\gamma^{(a-1)k}k\frac{1-q^k}{1-t^k}\partial_{a,k}\qquad(k>0)
\]
the currents of Fukuda, Ohkubo and Shiraishi~\cite{FOS} read
\begin{equation}\label{3.3}
 X^{(i)}(x)=\sum_{k\in\Z} X^{(i)}_k x^{-k}
 =\sum_{j_1<\cdots<j_i}u_{j_1}\cdots u_{j_i}
       :V_{j_1}(x)\cdots V_{j_i}(r^{1-i}x): .
\end{equation}
Successive arguments differ by a factor $r^{-1}$. Colons place multiplication before differentiation. The right Poincar\'e--Birkhoff--Witt (PBW) vector $\ket{X_D}$ of a tuple $D$ uses $X^{(i)}_{-k}$ acting on the vacuum, with $i$ increasing from left to right and $k$ running through the parts of $D^i$ in decreasing order. Reverse the order and change the signs for $\bra{X_D}$ on the left vacuum. These are bases at generic parameters~\cite{FOS,KacO}.

Write $\ket{K_T},\bra{K_T}$ for the two integral forms of~\cite{FOS}. Their leading coefficients relative to the product bases of ordinary Macdonald functions in the respective Heisenberg modes are
\begin{align}
 C_T^+&=\xi_T^+\prod_a c_{\lambda^a}\prod_{a<b} N_{\la^a\la^b}(q u_a/(t u_b)),\notag\\
 C_T^-&=\xi_T^-\prod_a c_{\lambda^a}\prod_{a<b} N_{\la^b\la^a}(q u_b/(t u_a)),\qquad
 c_\lambda=\prod_{(i,j)\in\lambda}(1-q^{\lambda_i-j}t^{\lambda'_j-i+1}) .
 \label{3.4}
\end{align}
For clarity put $n_i=|\lambda^i|$, $n(\lambda)=\sum_j(j-1)\lambda_j$ and use the superscript $\mathrm{rev}$ for reversal of the layer list. With the preceding choice of Heisenberg modes the monomials in \eqref{3.4} are
\begin{align}
 \xi_T^+(\uu)
 &=\prod_{i=1}^L
 (-1)^{(L-i+1)n_i}\gamma^{(i-1)n_i}
 u_i^{(i-L)n_i+\sum_{j\le i}n_j}\notag\\[-1mm]
 &\hspace{6mm}\times\prod_{i=1}^L
 q^{(i-L)(n((\lambda^i)')+n_i)}
 t^{(L-i-1)(n(\lambda^i)+n_i)},\notag\\
 \xi_T^-(\uu)&=(t\gamma^{1-L})^n
                 \xi^+_{T^{\mathrm{rev}}}(\uu^{\mathrm{rev}}).
 \label{3.5}
\end{align}
For the second formula, replace $i$ by $L+1-i$ in the first product and compare the framing powers in the two normalizations of~\cite{FOS}. Write
\begin{equation}\label{3.6}
 \ket{K_T}=\sum_D\alpha^+_{T,D}\ket{X_D},\qquad
 \bra{K_T}=\sum_D\alpha^-_{T,D}\bra{X_D}.
\end{equation}

The normalization used in~\cite{AwN} prescribes the distinguished PBW coefficient on each side. Its agreement with a product normalization was checked in low degrees for two layers in~\cite{AwA}. We start from the products \eqref{3.4}--\eqref{3.5} of~\cite{FOS}, so this agreement requires proof. We extract a larger family of coefficients from the vacuum matrix elements of~\cite{FOS}.

For $\cc=(c_1,\ldots,c_L)\in\N^L$ allowing zero entries put $1^{\cc}=((1^{c_1}),\ldots,(1^{c_L}))$. Only the expansion label $D=1^{\cc}$ is restricted to modes of absolute index one. The eigenvector label $T$ is arbitrary.

\begin{theorem}\label{6}
For $|T|=n$ and $\epsilon=+,-$ put $\delta_+=r,\delta_-=1$. With independent variables $y_i$ one has
\begin{equation}\label{3.7}
 \sum_{|\cc|=n}\alpha^\epsilon_{T,1^{\cc}}\prod_i y_i^{c_i}
 =\prod_{b\in T}\left(\sum_{i=1}^L
                  (-\delta_\epsilon/w_b)^{i-1}y_i\right).
\end{equation}
In particular the two normalization identities conjectured in~\cite{FOS} hold,
\begin{equation}\label{3.8}
 \alpha^\pm_{T,((1^n),\emp,\ldots,\emp)}=1 .
\end{equation}
\end{theorem}

\begin{proof}
Use the Mukad\'e operator $\mathcal V$ at argument one from the module with weights $\uu$ to that with weights $\vv$. Its defining relation~\cite{FOS} is
\begin{equation}\label{3.9}
 (1-z^{-1})X_{\vv}^{(i)}(z)\mathcal V
 =(1-r^i z^{-1})\mathcal V X_{\uu}^{(i)}(z),
 \qquad \bra0\mathcal V\ket0=1.
\end{equation}
For a positive integer $k$ the mode equations give
\begin{align}
 \bra0\mathcal V X_{\uu,-k}^{(i)}
 &=r^{-ik}\bra0\mathcal V \big(X_{\uu,0}^{(i)}-e_i(\vv)\big),\notag\\
 X_{\vv,k}^{(i)}\mathcal V\ket0
 &=\big(X_{\vv,0}^{(i)}-r^i e_i(\uu)\big)\mathcal V\ket0 .
 \label{3.10}
\end{align}
For the first identity take the coefficient of $z^{k-1}$ in \eqref{3.9} between the left vacuum and an arbitrary input. For $k>1$ every mode acting on the left vacuum vanishes, leaving an iteration by $r^{-i}$. At $k=1$ the zero mode on that vacuum gives $e_i(\vv)$. For the second identity take the coefficient of $z^{-k}$ on the right vacuum. This gives $X_{\vv,k}^{(i)}\mathcal V\ket0=X_{\vv,k-1}^{(i)}\mathcal V\ket0$ for $k>1$. At $k=1$ the two zero modes give the second line.

Filter the symmetric polynomials of the external weights by assigning degree one to each $e_i$, independently of $i$. In $\bra0\mathcal V\ket{X_S(\uu)}$ the external weights are $\vv$. In $\bra{X_S(\vv)}\mathcal V\ket0$ they are $\uu$. Both are polynomials in those elementary functions of filtered degree at most $|S|$. To prove this inductively, strip off the mode next to $\mathcal V$ in \eqref{3.10}. The zero mode acts on an internal space of degree $|S|-k$, independent of the external weights. Expand the resulting state in the PBW basis of that smaller degree. The other term multiplies a matrix element of this same degree by a single $e_i$. The filtered degree $|S|$ can be attained only by $k=1$ and the second term at every step. Thus the homogeneous parts of degree $n$ vanish unless $S=1^{\cc}$. In that case the parts are respectively
\begin{equation}\label{3.11}
 \prod_i(-r^{-i}e_i(\vv))^{c_i},\qquad
 \prod_i(-r^i e_i(\uu))^{c_i}.
\end{equation}

The factorized matrix element proved in~\cite{FOS} has the following two vacuum cases, with $w_b$ computed at the weights of the nonempty state in each line,
\begin{align}
 \bra0\mathcal V\ket{K_T(\uu)}
 &=r^{-n}\prod_{b\in T}\left[w_b\prod_{j=1}^L(1-v_j/w_b)\right],\notag\\
 \bra{K_T(\vv)}\mathcal V\ket0
 &=(-r)^{Ln}\prod_{b\in T}\left[w_b^{1-L}\prod_{j=1}^L(u_j-w_b/r)\right].
 \label{3.12}
\end{align}
These formulas follow by reversing the column index within each row of the Nekrasov factor against the empty partition. For example the two factors against the vacuum are
\[
 N_{\emp,\lambda}(qs\,v/u)=
       \prod_{b\in\lambda}(1-v/(u\chi_b)),\qquad
 N_{\lambda,\emp}(qs\,v/u)=
       \prod_{b\in\lambda}(1-v\chi_b/(ru)).
\]
The product of the unshifted box weights in $\lambda$ is $q^{n(\lambda')}t^{-n(\lambda)}$. This absorbs the framing monomials of~\cite{FOS}. In particular \eqref{3.12} uses their integral forms before any assumption on their expansion in the PBW basis.

By \eqref{3.11}, the highest filtered part in the first line of \eqref{3.12} is the polynomial on the left of \eqref{3.7} at $y_i=-r^{-i}e_i(\vv)$. Its factor at $b$ on the right of \eqref{3.12} is $r^{-1}\sum_{i\ge1}(-1)^i w_b^{1-i}e_i(\vv)$, with $i\le L$. This is precisely the corresponding factor in \eqref{3.7}. In the second line the factor of highest degree is $\sum_{i=1}^L(-r)^i w_b^{1-i}e_i(\uu)$, which gives the claimed formula at $y_i=-r^i e_i(\uu)$. Algebraic independence of the elementary functions proves both identities.
\end{proof}

For $L\ge2$, restricting \eqref{3.7} to $y_1,y_2$ gives all elementary symmetric functions of the inverse box weights, with explicit signs and powers of $r$. At a collision we use only the coefficient of $y_1^n$.

The factor $r^i$ in \eqref{3.9} can also be checked at $L=i=1$. The second line of \eqref{3.10} gives $\bra0 X^{(1)}_{v,1}\mathcal V\ket0=v-ru$, in agreement with the second line of \eqref{3.12} for one box and \eqref{3.8}.

\subsection{Exchange of layers and the two determinants}

The exchange of adjacent factors has been studied in~\cite{AwR,GN}. We need its normalization on both lists of integral eigenvectors. The coefficient in \eqref{3.8} fixes the scalar without permuting the PBW label.

\begin{lemma}\label{7}
The PBW coefficients are invariant under simultaneous permutation of the parameters and the partitions in $T$, leaving $D$ fixed.
\end{lemma}
\begin{proof}
We construct an exchange preserving the two PBW lists and then apply \eqref{3.8}.

For an adjacent exchange $\sigma$ of $a,b=a+1$ define the map on monic eigenvectors by
\begin{equation}\label{3.13}
 G_T\longmapsto
 \left(\prod_{v\in\la^a}\Psi_\emp(u_a\chi_v/u_b)^{-1}
 \prod_{w\in\la^b}\Psi_{\la^a}(u_b\chi_w/u_a)\right)
 G_{\sigma T}(\sigma\uu).
\end{equation}
Here $\chi_v=q^{j-1}s^{i-1}$ omits the spectral parameter. The ratio of the new addition coefficient to the old one is the ratio of the displayed scalars after and before adding. For an addition in $b$ this follows from the second product. For an addition in $a$, use $g(y)g(1/y)=1$ in \eqref{3.1}. The ratio for removal is inverse by the complementary product in the rule for $D$ above. Thus the map intertwines $U,D,H$ and preserves both vacua. It intertwines all first-current modes since $X^{(1)}_0=\sum u_a-(1-q)(1-s)H$ and
\[
 [X^{(1)}_k,U]=(q-1)X^{(1)}_{k-1},\qquad
 [D,X^{(1)}_k]=(1-s)X^{(1)}_{k+1}.
\]

To obtain the other currents, take the product of $i$ first currents with arguments $x_1,\ldots,x_i$. In $V_a(x_j)V_b(x_k)$, for $j<k$ and $y=x_k/x_j$, the normal ordering factor is
\[
 F(y)=\frac{(1-y)(1-y/r)}{(1-qy)(1-sy)}
 \quad(a=b),\qquad
 F(y)/F(ry)\quad(a<b),\qquad 1\quad(a>b).
\]
Between fixed homogeneous components these products are rational after normal ordering. The equality of the expansions for successive small ratios therefore holds as a rational identity. At $x_j=r^{j-i}x$ all factors are regular. Adjacent colours must strictly decrease since $F(r)=0$ and $F(r^j)$ for $j>1$ is finite and nonzero. Reordering the remaining normally ordered terms gives \eqref{3.3}. This proves intertwining on both PBW lists, using the inverse map on covectors. Each integral vector goes to the corresponding eigenline, with scalar one by \eqref{3.8}. Indeed the coefficient of the distinguished PBW vector is one on both sides, and neither PBW list is permuted internally by the exchange. Adjacent transpositions generate all permutations.
\end{proof}

We now separate the two determinant orders in the Kac formula~\cite{FOS,KacO}. We give the local calculation since the choice of the unit determinant in section~4 depends on the order of the layers.

\begin{lemma}\label{8}
At the prime $(z_b-z_a)$ for $a<b$ in one group, the determinant of the right PBW list in regular Fock coordinates has order
\begin{equation}\label{3.14}
 \begin{cases}
 P_L(n-hv),&o_b-o_a=(h,v),\quad h,v>0,\\
 0,&\text{otherwise}.
 \end{cases}
\end{equation}
The left list has the reversed criterion. Both determinants are units at every other height-one prime of $S_\mm$.
\end{lemma}
\begin{proof}
The Kac determinant~\cite{FOS,KacO} gives the sum of the two orders. Its spectral factors apart from units are
\[
 \prod_{a<b}\prod_{i,j\ge1,\ ij\le n}
 \big((u_a-q^i s^j u_b)(u_b-q^i s^j u_a)\big)^{P_L(n-ij)} .
\]
In particular the sum is zero for noncomparable origins, and separately each order is nonnegative by \eqref{3.3}.

Suppose $h,v>0$. Compare the original order with the order obtained by exchanging the two positions, carrying the variables and labels with their layers. The determinant of the coefficient matrix in \eqref{3.6} is unchanged up to sign by lemma~\ref{7}. The full right integral determinant has order $\sum_T m_{ab}(T)$ by triangularity and \eqref{3.4}. In the new order it has order $\sum_T m_{ba}(T)$. All factors involving other pairs are units at this prime. By lemma~\ref{5}, the original right determinant therefore exceeds the new one in order by $P_L(n-hv)$. This is the entire order of the pairing. Both assertions follow, including the opposite strict ordering by exchange.
\end{proof}

\section{The integral eigenvectors at a collision}

Put $R=S_\mm$ and use the deformation \eqref{1.3}. Newton's identities show that the first $n$ moments distinguish the fibres at $\zz=0$. Choose a linear combination separating them. Its characteristic polynomial factors into the products over the fibres, with pairwise unit resultants in $R$. The Chinese remainder projections give free summands $M_\T$ of ranks $|\T|$, since a projective module over a local ring is free. The Cayley--Hamilton theorem makes these projections orthogonal idempotents. On reduction the $j$-th moment on each image has characteristic polynomial $(x-C_j)^{|\T|}$ by its generic spectrum. Thus the images are precisely the joint generalized eigenspaces. The same construction with a single summand applies in degree zero.

Over the fraction field consider the following two maps, restricted here to the indicated $R$-modules,
\begin{align}
 M_\T^\vee&\longrightarrow \operatorname{Frac}(S)^\T,
 & f&\longmapsto (f\ket{K_T})_{T\in\T},\notag\\
 M_\T&\longrightarrow \operatorname{Frac}(S)^\T,
 & v&\longmapsto (\bra{K_T}v)_{T\in\T}.
 \label{4.1}
\end{align}
We prove that their images in \eqref{4.1} are $\J^+_\mm$ and $\J^-_\mm$. Both images are free and of full rank. Hence each equals the intersection of its localizations at all primes of height one, by expressing a fraction field vector in a free basis and using unique factorization in $R$. For the two modules defined by divisibility the intersection statement follows directly from \eqref{1.6}.

At a height-one prime other than the relevant pair differences, the moments separate every tuple modulo the prime. Indeed a coincidence of weight multisets pairs individual boxes of equal specialized weight. Different constant terms in \eqref{1.3} give a unit difference over $R$, and identical constant terms from distinct layers give a scalar times a difference $z_b-z_a$. At $(\Delta)=(z_b-z_a)$ for a pair in the same group, the unsplit sets are exactly the cubes for that pair. In either case we can project further to these sets over the localized ring by the same argument as for $M_\T$.

On each such summand the matrix of the generic monic eigenvectors has determinant a unit in any regular basis, even if some entries have poles. In the product Macdonald basis the projector is triangular, with diagonal one at the chosen labels and zero elsewhere. The projections of those basis vectors have a unitriangular minor on the corresponding rows and form a basis by the rank. The monic eigenvectors have a unitriangular minor on the same rows. This proves the determinant assertion. The opposite triangular argument applies to the left eigenvectors. Consequently at the primes with single labels and no vanishing factors both maps have full image. On a pair cube of dimension $e$, the two determinants have orders
\begin{equation}\label{4.2}
 e2^{e-1}+2^e\eps^+,\qquad e2^{e-1}+2^e\eps^-
\end{equation}
by \eqref{3.4} and lemma~\ref{5}.

\subsection{The local moment algebra}

Use the discrete valuation ring $R_{(\Delta)}$ and write $B$ for the ring on a single cube given by \eqref{2.3} over this ring. Formula~\eqref{1.8} is affine in the signs, by lemma~\ref{4}. The coefficient of $\sigma_i$ is, up to sign,
\begin{equation}\label{4.3}
 ((1+z_b)^p-(1+z_a)^p)\sum_{x\in E_i} x^p ,
\end{equation}
where $E_i$ is the set of weights moved on that excursion, evaluated at zero. They are distinct within the union of the $E_i$ by independence of $q,s$. Divide the coefficient matrix by $\Delta$ and reduce modulo $\Delta$. For $p=1,\ldots,|\bigcup_i E_i|$, the rows acquire nonzero factors $p(1+z_a)^{p-1}$. What remains consists of disjoint nonempty sums of columns of an invertible Vandermonde matrix multiplied by nonzero column weights. It has full column rank. After subtracting the value at the zero vertex we can therefore obtain each $\Delta\sigma_i$ by a regular linear combination of the moments. Their algebra on this cube is precisely $B$.

Whenever the right PBW determinant is a unit, the covector extracting the coefficient in \eqref{3.8} is regular. Its restriction to the summand has image $1$ in the first map in \eqref{4.1}. Hence that image contains $B$ since the moments act by the diagonal multipliers. In this case $\eps^+=0$ by lemma~\ref{8} and the meeting count in lemma~\ref{5}. The determinant orders of the two lattices in \eqref{4.2} and \eqref{2.3} therefore coincide on the right side. Their inclusion has unit determinant and gives equality. The same holds for the second map when the left determinant is a unit. By lemma~\ref{8} at least one applies. To pass to the other map we need the unit of the eigenvector pairing, in addition to its order.

\subsection{The pairing on a cube}

For the scalar product $N_T=\bra{K_T}K_T\rangle$ the formula of~\cite{FOS} is
\begin{equation}\label{4.4}
 N_T=\big((-1)^L\gamma^2\prod_a u_a\big)^n
 \left(\prod_{v\in T}(w_v\gamma^{-2})\right)^{2-L}
 \prod_{a,b}N_{\la^a\la^b}(q u_a/(t u_b)).
\end{equation}

\begin{lemma}\label{9}
On the cube of the pair $a,b$, put $|\sigma|=\sum_i\sigma_i$. Then
\begin{equation}\label{4.5}
 \left(\frac{N_T}{(-1)^{|\sigma|}\Delta^{e+\eps^++\eps^-}}\right)_{\sigma}
 \in B^\times .
\end{equation}
\end{lemma}
\begin{proof}
An element of $B$ all of whose values are units is invertible in $B$. Indeed its multiplication matrix has unit determinant, computed after extension to the fraction field. A function of a single sign whose two values are congruent modulo $\Delta$ lies in $B$. Thus the monomial in \eqref{4.4} is a unit in $B$ by the independent transfers of lemma~\ref{4}.

Every vanishing factor contributes $\Delta/(1+z_b)$ for the order $a,b$ and $-\Delta/(1+z_a)$ for the opposite order. By \eqref{2.5}, after removal of the indicated powers and sign their product is a fixed unit times a product of one-sign functions congruent to one modulo $\Delta$. It remains to treat all the nonvanishing factors together.

Write $F_\lambda=\sum_{(i,j)\in\lambda}X^{j-1}Y^{i-1}$ and use a bar for inversion of monomials. We need the instanton character identity~\cite{NYS} in the form
\begin{align}
 &\sum_{(i,j)\in\lambda}X^{\lambda_i-j+1}Y^{i-\mu'_j}
  +\sum_{(i,j)\in\mu}X^{j-\mu_i}Y^{\lambda'_j-i+1}
 \notag\\
 &\hspace{14mm}=XY F_\lambda+\overline F_\mu
              -(1-X)(1-Y)F_\lambda\overline F_\mu .
 \label{4.6}
\end{align}
For $\lambda=\emp$ this follows by reversing the columns in each row. On adding $(i,j)$ to $\lambda$, the increment on the left divided by $X^jY^i$ is
\[
 (X-1)\sum_{k<j}X^{-k}Y^{-\mu'_k}
   +X^{1-j}Y^{-\mu'_j}
   +(Y-1)\sum_{h=1}^{\mu'_j}X^{-\mu_h}Y^{-h},
\]
where $k$ starts at one. Summing $\sum_{(h,k)\in\mu}X^{-k}Y^{-h}$ first by columns for $k<j$ and by rows for $k\ge j$ gives exactly this expression as the corresponding increment on the right.

Consider formal sums of multiplicative weights. The monomials $m$ in all factors $1-m$ in the last product in \eqref{4.4}, counted with multiplicity, have sum
\begin{equation}\label{4.7}
 qs F\overline W+W\overline F-(1-q)(1-s)F\overline F,\qquad
 F=\sum_{v\in T} w_v,\quad W=\sum_a u_a .
\end{equation}
This follows by multiplying \eqref{4.6} by $u_a/u_b$ for each ordered pair at $X=q,Y=s$. The monomials here can be kept formal in the independent $u_a,q,s$ until after expansion.

Discard on both sides every monomial which specializes to $1$ modulo $\Delta$. On the remaining formal sum use the multiplicative operation sending a signed term $\pm m$ to $(1-m)^{\pm1}$. All denominators are units of the local ring. To see that the result belongs to $B$, group the entries of $F$ by their value modulo $\Delta$. Each group is a fixed list of weights and a list of individual entries controlled by single signs, since only the layer of a transferred box changes. Each entry belongs to $B^\times$. For each product of two groups in \eqref{4.7}, including the monomial multiplier and any inversion, the whole group is discarded or the whole group is retained. In the retained case every factor $1-m$ is in $B^\times$. This proves the assertion for the nonvanishing factors, and hence \eqref{4.5}.
\end{proof}

The pairing of the images in \eqref{4.1} is $\sum_T f_T g_T/N_T$ by orthogonality. It is perfect since the two regular summands are dual. On the other hand $B$ is self-dual for
\begin{equation}\label{4.8}
 (f,g)\longmapsto\Delta^{-e}\sum_\sigma(-1)^{|\sigma|}f_\sigma g_\sigma .
\end{equation}
For one sign the matrix on $1,\Delta\sigma$ has determinant $-1$. Tensoring gives the assertion. If just one PBW determinant is a unit, the corresponding image is $B$ and the other is $\Delta^{\eps^++\eps^-}B$ by lemma~\ref{9}. The sign belonging to the unit side has $\eps=0$. This proves the required images on every cube and hence over $R$.

On a single sign, $\partial_F$ for the full edge is the difference of the two values. On the whole cube the analogous full-face sum is the coefficient of $\prod_i\sigma_i$. Thus the pairing in \eqref{4.8} tests the top coefficient of a product, including when the cube consists of one vertex.

The local images recover the spectral denominators of~\cite{Den}. Over $R_{(\Delta)}$, projection of $\Delta^{\eps^+}B$ onto any vertex has image $\Delta^{\eps^+}R_{(\Delta)}$ since $1\in B$. By the first map of \eqref{4.1} this image is the ideal of the coordinates of $\ket{K_T}$. Its common zero has order $\eps^+$, whereas the leading coefficient in regular Fock coordinates has order $m_{ab}$. Thus $G_T$ has pole order $m_{ab}-\eps^+=e_-$. The second map gives common order $\eps^-$ for $\bra{K_T}$. The row dual to $G_T$ is the corresponding left integral vector multiplied by the right leading scalar and divided by $N_T$. By \eqref{4.5} its pole order is $e_+$. Their outer product has pole order $e_-+e_+$. These orders determine the least spectral denominators. At an intersection the full images in \eqref{4.1} also record relations between the coordinates at different vertices.

It follows that $\J^\pm$ are graded free over $S$. Indeed homogeneous lifts of a basis modulo $\mm$ generate by the graded Nakayama lemma. Their number equals the rank since the localization at $\mm$ is free. They are therefore independent. This proves \eqref{1.7} and \eqref{1.8}. To see already that $\B$ is free, order the layers so that in each group
\begin{equation}\label{4.9}
 o_a\ll o_b\ \Longrightarrow\ b<a .
\end{equation}
Such an order always exists. We call it compatible. Then $\J^+=\B$ and the latter is unchanged under permutation of the layers with their variables. We prove the generation assertion of theorem~\ref{1} in section~5.

\begin{corollary}\label{10}
Both integral eigenvectors are Laurent polynomial in the spectral parameters over $\kk$. In an order satisfying \eqref{4.9}, the dual of each joint generalized eigenspace is the regular module of $\B/\mm\B$ for its natural multiplication action. For any permutation the generic exchange map of lemma~\ref{7} is regular in degree $n$ at the specified parameters precisely when the target $\J^+$ is contained in the source $\J^+$ on every fibre, after identifying labels and variables. The map on duals is reduction of this inclusion.
\end{corollary}
\begin{proof}
Both images in \eqref{4.1} have regular coordinates for every choice of the nonzero $U_a$, also over arbitrary extension fields. Thus the integral forms have no poles on the spectral torus. The second assertion follows from $\J^+=\B$. By lemma~\ref{7} the generic exchange identifies the normalized eigenvectors, so its transpose acts as the identity on the tables in \eqref{4.1}. Regularity is equivalent to inclusion over $R$, equivalently over $S$ by homogeneity. For the entire degree this test is imposed on every fibre.
\end{proof}

\section{Graded instanton varieties and cohomology with supports}

For a fibre $\T$ work over $\C$ with one variety for each group in \eqref{1.3} and take their product $Y$. We tensor rational cohomology with $\kk$ throughout. We identify a restriction to the fixed points with its tuple of values. The torus $\TT=(\C^\times)^L$ scales the framing lines. We take $z_a$ to be the equivariant first Chern class of its $a$-th character. Thus $S=H^*_\TT(\mathrm{pt})$ with degrees halved. In one group let $W$ have one basis vector per layer, of degree $o_a$, and fix a graded vector space $Q$ with $\dim Q_P=m_{g,P}$. Use quadruples
\begin{align}
 &X,Y_2:Q\to Q,\quad I:W\to Q,\quad J:Q\to W,\qquad
 [X,Y_2]+IJ=0 ,\notag\\
 &\deg X=(1,0),\quad \deg Y_2=(0,1),\quad\deg I=0,\quad\deg J=(1,1).
 \label{5.1}
\end{align}
Impose stability, meaning that the words in $X,Y_2$ applied to $I(W)$ span $Q$. Divide by graded changes of basis of $Q$. Write $\QQ_{g,P}$ for its tautological bundles. On the framing maps the action of $t\in\TT$ is $(I,J)\mapsto(It^{-1},tJ)$. Use a cocharacter with exponents $c_1>\cdots>c_L$. Let $Z^+$ be the locus where the limit exists at zero, and $Z^-$ the corresponding locus for the inverse cocharacter.

These spaces are graded quiver varieties of type $A$~\cite{Zeg,NakG}. Place $Q_{x,y}$ at vertex $x-y$ in degree $x+y$ and $W_{l,d}$ at vertex $l-d$ in degree $l+d-1$. Every arrow in \eqref{5.1} raises the degree by one. The first two arrows go to neighbouring vertices in opposite directions, giving the signed moment equation of the doubled quiver. A finite chain containing the support suffices. Dualizing and reversing the grading, with the usual sign change on a framing map, exchanges generation with the stability convention excluding invariant subspaces in the kernel of the outgoing framing map.

The prescribed graded dimensions select a connected component when nonempty~\cite{KTWWY}. The attracting sets for an ordered splitting of the framing and their stratifications enter Nakajima's construction of tensor products~\cite{NakG,NakT}. Here we compute the two restriction images with supports, including the extra factor for an ordered meeting, and compare them with the lattices in \eqref{4.1}. We include the geometric argument in our grading conventions.

\begin{theorem}\label{11}
The variety $Y$ is smooth and connected, and its $\TT$-fixed points are indexed by $\T$. Under restriction to these points, forgetting supports before restriction, one has
\begin{equation}\label{5.2}
 H^*_\TT(Y)=\B,\qquad H^*_{\TT,Z^\pm}(Y)=\J^\pm .
\end{equation}
In particular the lists of degrees of free generators of $\J^\pm$ are respectively
\begin{equation}\label{5.3}
 D_T^+=\sum_{a<b}m_{ab}(T),\qquad D_T^-=\sum_{a<b}m_{ba}(T),\qquad T\in\T .
\end{equation}
The tuple $h_j$ is the restriction of the class
\begin{equation}\label{5.4}
 \sum_{g,P=(x,y)}(\tau_g q^x s^y)^j\!
       \sum_{\alpha\text{ root of }\QQ_{g,P}}(1+\alpha)^j .
\end{equation}
These classes generate $H^*_\TT(Y)$ over $S$ after localization at $\mm$.
\end{theorem}

\subsection{Grading, fixed points and cells}

The Atiyah--Drinfeld--Hitchin--Manin data in \eqref{5.1} describe a union of components of a torus fixed locus in the smooth framed instanton variety~\cite{NYS}. To see this, forget the grading and let $(x,y)\in(\C^\times)^2$ act by
\[
 (X,Y_2,I,J)\longmapsto
 (x X,yY_2,I\rho,xy\rho^{-1}J),\qquad \rho_{aa}=x^{l_a}y^{d_a}.
\]
On fixed data there is a unique compensating change of basis, since generation makes the stabilizer trivial. Its weights on the images of words in $X,Y_2$ applied to the framing give the indicated grading. Conversely this grading gives such a change of basis. The ranks of weight bundles are locally constant. This proves smoothness by smoothness of torus fixed loci in characteristic zero.

We record a projective presentation over an affine space. Take the free space of words applied to $W$, truncated above a common length bound beyond which every image vanishes by the grading. A quotient onto $Q$ in each degree has kernels stable under prepending either arrow. Record also the map to $W$ given by $J$ on the images of all these words. The conditions that this map factors through the quotients and that the relation in \eqref{5.1} holds are closed. This describes $Y$ as closed in a product of quotient Grassmannians times the affine space of these recorded maps. In particular it is projective over the affine space. The only possible affine coordinates are entries
\begin{equation}\label{5.5}
 (J\,w(X,Y_2)I)_{ba},\qquad o_a\ll o_b ,
\end{equation}
of weight $z_b-z_a$. Here $w$ ranges over the words including the empty one. The supports $Z^\pm$ are closed, defined by vanishing of the coordinates of negative weight for the chosen cocharacter or its inverse. This follows from projectivity over the affine space, or directly by taking limits in the product.

At a cocharacter fixed point all entries in \eqref{5.5} vanish, so generation gives $J=0$ and the arrows commute. Each graded kernel splits into the distinct colours. In each colour the commutative monomials have distinct bidegrees. The surviving monomials form an ordinary Young diagram. This gives precisely the points $\T$, which are also the $\TT$-fixed points. The weight of the tautological line of a surviving monomial of colour $a$ is $z_a$. This proves the restriction formula \eqref{5.4}.

The tangent multiplicity of $z_b-z_a$ at $T$ is $m_{ab}(T)$. For a direct verification take the infinitesimal variations of the four arrows in \eqref{5.1}, subtract graded changes of basis, and subtract the equation of degree $(1,1)$. The change of basis map is injective and the differential of the equation is onto by stability in the ungraded problem~\cite{NYS}, hence also on taking the torus invariants. In variables $X_1,X_2$ put $Z^P=X_1^x X_2^y$ and $F_a=Z^{o_a} F_{\la^a}(X_1,X_2)$. The coefficient from source $a$ to target $b$ in the same group is the constant term of
\begin{equation}\label{5.6}
 Z^{-o_a} F_b+(X_1 X_2)^{-1}\overline F_a Z^{o_b}
 -(1-X_1^{-1})(1-X_2^{-1})\overline F_a F_b .
\end{equation}
The first two terms come from $I,J$. Inverting both variables and factoring out $Z^{o_a-o_b}$ leaves the right hand side of \eqref{4.6} with $(\lambda,\mu)=(\lambda^a,\lambda^b)$. Taking the constant term after restoring that monomial counts exactly the zeros in \eqref{2.4}. For $a=b$ there is no constant term by the arm in the first sum and the leg in the second. The sum of all the multiplicities is constant since the dimensions in the deformation complex depend only on the prescribed grading. In particular the tangent space has no zero weight for any cocharacter with distinct exponents.

The attracting cells at the fixed points have codimensions $D_T^+$ in $Y$ by the sign of the tangent weights. We explain the cell argument here since some points may have no limit. Around each fixed point choose as a graded basis of $Q$ the surviving monomial images in a fixed word order. The resulting invariant chart is affine, given by the arrow equations and the equations fixing those basis images. The entire attracting cell lies in the chart by invariance and openness. In an equivariant affine embedding the negative coordinates vanish on the cell and the zero coordinates have their values at the fixed point. This describes the cell as a closed cone with positive weights. Smoothness at its vertex and the positive tangent space follow by choosing eigenfunctions lifting a basis of the cotangent space as formal parameters in the smooth chart. In that completed ring the equations of the cell set the nonpositive parameters to zero, since a monomial using only positive parameters has positive weight. A positively graded cone smooth at its vertex is affine space, by lifting the cotangent basis to homogeneous generators and comparing dimensions. This is the isolated fixed point case of the Bia{\l}ynicki-Birula decomposition~\cite{BBi,HRVQ}.

In the compatible order \eqref{4.9}, all the coordinates in \eqref{5.5} have positive weight. Every point then has a limit by projectivity over the affine space. Each connected component consequently contains a fixed point. This also verifies purity of the dimension in the preceding tangent calculation, before we establish connectedness.

The cells give a filtration by closed unions in $Z^+$. Indeed in the product Pl\"ucker embedding the lowest nonzero weight of the projective coordinate determines the weight space of its limit. Vanishing of all coordinates below a chosen weight is closed. Within one stratum the projection to that weight space gives the limit, with finite image since the affine coordinates tend to zero. Thus the cells of equal limiting weight can be taken in any order. The same argument works in $Z^-$. The classes of the closures in equivariant Borel--Moore homology give free bases, by the exact sequences of the filtration and the even degrees of the cells. Equivariant duality on smooth $Y$ identifies these groups with cohomology with supports in the indicated codimensions~\cite{AFul}. Their restrictions are triangular, with diagonal entries the Euler classes of the normal spaces to the cells at their fixed points. In particular the restrictions are injective and the determinants are, up to signs,
\begin{equation}\label{5.7}
 \prod_{T\in\T}\prod_{a<b}(z_b-z_a)^{m_{ab}(T)}
 \quad\text{and}\quad
 \prod_{T\in\T}\prod_{a<b}(z_b-z_a)^{m_{ba}(T)} .
\end{equation}

\subsection{Comparison with the face conditions}

First take a compatible order. All affine coordinates in \eqref{5.5} have positive weight, so $Z^+=Y$. The ordinary equivariant restriction image contains the moments by \eqref{5.4}. At a prime $(z_b-z_a)$ the moment algebra already contains the separate cube idempotents by the resultant argument of section~4, and gives exactly \eqref{2.3} on each cube by \eqref{4.3}. The determinant orders of the restriction image agree with those of these cube rings by \eqref{5.7} and \eqref{2.5}. No other prime occurs in the determinant. This proves $H^*_\TT(Y)=\B$ by intersection over height one in $S$. Equivalently one can compare first over $R$ and use homogeneity. The result is independent of how the layers were ordered.

For any order the supported image is contained in $\B$. Fix $a<b$ with $o_a\ll o_b$ and consider the fixed locus of the subtorus $t_a=t_b$. Its data split into one piece for $a,b$ and single-colour pieces because this subtorus has distinct characters on the other lines. Graded dimensions of the pieces are locally constant. Fixing the other diagrams leaves a smooth two-colour variety with exactly the given cube as fixed points. The only possible affine entries on this variety run from $a$ to $b$. They have negative cocharacter weight. Hence the restriction of $Z^+$ to it lies over the origin and is proper.

Pull back a supported class $f$ to this two-colour variety, multiply it by an ordinary equivariant class $g$ and integrate with proper support. After localization at $(\Delta)$ the restriction of $g$ on the cube can be any element of the cube ring $B$, by the ordinary result just proved. The inclusion pulls a class back with support in the inverse image of its support. The Euler denominators are those of the two-colour variety. Thus fixed point localization~\cite{AFul} gives
\begin{equation}\label{5.8}
 \sum_{\sigma}\frac{f_\sigma g_\sigma}
 {(-1)^{|\sigma|}\Delta^{e+\eps^+}}\ \in R_{(\Delta)} .
\end{equation}
Indeed only the mutual tangent weights of the pair survive on this fixed locus. Their Euler product has the stated sign by \eqref{2.5}, since $\eps^-=0$. One can apply localization to the Borel--Moore class with proper support first and then push to a point. By \eqref{4.8} the restriction of $f$ belongs to $\Delta^{\eps^+}B$. Every other pair requires only the ordinary divisibilities. Thus the supported restriction image lies in $\J^+$. Equality follows from \eqref{5.7}, \eqref{4.2} and freeness by the same determinant comparison. Inverting the cocharacter gives $\J^-$. The closure bases prove \eqref{5.3}.

\subsection{Generation by the moments}

We give the descent of the tautological generation statement to the graded variety. For the ungraded stable framed Jordan quiver variety, McGerty and Nevins~\cite{MNKir} prove generation by the Chern classes of the tautological bundle, also equivariantly for the grading torus. The stability here is the generating condition in \eqref{5.1}. It is a generic stability in the single vertex problem. Localize in the two grading characters. The torus localization theorem identifies the localized ring with that of its fixed locus~\cite{AFul}. Restrict further to the open and closed part of the fixed locus given by the prescribed weight dimensions. There the tautological bundle splits as the bundles $\QQ_{g,P}$ tensored with characters. The restricted Chern classes are therefore polynomials in the ordinary Chern classes of the graded bundles with coefficients in the field of grading characters. The grading torus with coordinates $x,y$ acts trivially on its fixed locus. It is distinct from the framing torus $\TT$. Descent by this field extension proves that the ordinary Chern classes generate its ordinary cohomology over $\Q$. Take the product over groups. In particular $H^0(Y)=\Q$ before extension of scalars, so $Y$ is connected. This argument also shows that the odd cohomology vanishes.

Returning to the framing torus, the equivariant lifts give a free basis after choosing polynomials lifting a basis of ordinary classes, by Leray--Hirsch~\cite{AFul}. Modulo $\mm$ the class \eqref{5.4} minus $C_j$ equals
\begin{equation}\label{5.9}
 \sum_{g,P=(x,y)}\sum_{k=1}^{\dim Y}
   (\tau_g q^x s^y)^j\binom jk\,
       p_k(\QQ_{g,P}) ,
\end{equation}
where $p_k$ is the ordinary power sum of the Chern roots. Omit zero ranks. The sequences $j\mapsto x^j\binom jk$ for the distinct nonzero weights $x$ and the indicated $k$ are independent on the positive integers, by the different poles and pole orders of their generating functions. Thus \eqref{5.9} recovers all the power sums and hence all the Chern classes over $\kk$. Nakayama's lemma gives the generation over $R$. This proves theorem~\ref{11} and completes theorem~\ref{1}.

\begin{corollary}\label{12}
Within a fibre the right integral eigenvectors specialize to a single common vector. This vector is nonzero if and only if no pair cube in the fibre has $\eps^+=1$. For the left integral eigenvectors the same assertion uses $\eps^-$. On a line $z_a=h v_a$ with pairwise distinct $v_a\in\kk$, the elementary divisors of the right and left lists over $\kk[[h]]$ have exponents $D_T^+$ and $D_T^-$, respectively.
\end{corollary}
\begin{proof}
Every element of $\B$ has constant term independent of $T$, by connectedness and \eqref{5.2}. If any vertex condition forces that term to vanish, the whole list vanishes by \eqref{4.1}. Otherwise the relevant ideal equals $\B$ and contains $1$. For the elementary divisors take the homogeneous bases giving \eqref{5.7}. After factoring the powers of $h$ from the columns the remaining evaluation matrices are invertible by pairwise distinctness. The bases in \eqref{4.1} change these matrices only by regular invertible operations.
\end{proof}

For $U_a=r^{a-1}$ in the displayed order, the right vectors always survive. The left vectors survive precisely on nested labels. Indeed \eqref{2.2} for adjacent layers gives nesting. If all adjacent heights are strictly ordered at every cut, all heights are distinct and their order is forced in the entire fibre. Each step changes a difference by at most one, and the initial order is fixed. Thus a nested fibre is a singleton. Every nonnested label gives a meeting for an adjacent pair. In particular one can detect the plane partition labels by simultaneous nonvanishing of the two integral forms. A simple eigenvalue alone does not suffice. For two layers the label $(\emp,(1))$ has a simple eigenvalue but a vanishing left integral form.

\section{Projective fibres and plane partitions}

\subsection{The reduction to commuting arrows}

Work with one group satisfying \eqref{1.13}, with the common spectral scale set to one. Write $m_P$ for the translated multiplicities and $\T_m$ for the fibre. All the affine coordinates in \eqref{5.5} are absent. Hence $J$ vanishes on every generating word and stability gives $J=0$. It follows from \eqref{5.1} that $X$ commutes with $Y_2$. In particular both supports are the full variety and
\[
 \J^+=\J^-=\B .
\]
This equality also follows directly from the vanishing of both meeting exponents in \eqref{1.5}.

More explicitly, let $W$ have a basis $e_a$ of degrees $o_a$ and set $\deg x=(1,0)$, $\deg y=(0,1)$. The commuting arrows identify $Y$ with the variety $\Y_m$ of graded quotients
\begin{equation}\label{6.1}
 W\otimes\C[x,y]\twoheadrightarrow Q,\qquad \dim Q_P=m_P.
\end{equation}
The map sends $e_a\otimes x^i y^j$ to $X^iY_2^j I(e_a)$, and the quotient recovers all the data up to the graded change of basis. The source in degree $P$ identifies with $W_{\le P}=\spanof\{e_a:o_a\le P\}$ in coordinatewise order. The kernels $K_P$ have dimension $\dim W_{\le P}-m_P$ and satisfy
\[
 K_P\subseteq K_{P+(1,0)},K_{P+(0,1)}.
\]
These are closed incidence conditions in a finite product of Grassmannians, since $K_P=W_{\le P}$ off the support. This proves projectivity. Theorem~\ref{11} gives smoothness, connectedness and the tangent multiplicities. The tangent spaces and attracting cells of section~5 give the dimension and Poincar\'e polynomial in half-degrees,
\begin{align}
 \delta=\dim\Y_m&=\sum_{a\ne b}m_{ab}(T),\qquad T\in\T_m,\notag\\
 B_m(z)&=\sum_j\dim H^{2j}(\Y_m,\Q)z^j
        =\sum_{T\in\T_m}z^{D_T^+}.
 \label{6.2}
\end{align}

\begin{theorem}\label{13}
Under \eqref{1.13} the algebra of moments on $M_{\T_m}$ over $R$ is
\begin{equation}\label{6.3}
 \A_m=H^*_{\TT}(\Y_m,\Q)\otimes_{\Q[\zz]}R .
\end{equation}
It acts by the regular representation, with $H_j$ acting by the class in \eqref{5.4}. At $\zz=0$ the algebra is the ordinary cohomology ring over $\kk$. The blocks of $H$ are given by \eqref{1.11} with $b_j=[z^j]B_m(z)$. The joint eigenspace of the moments in this fibre is one-dimensional.
\end{theorem}

\begin{proof}
The two images in \eqref{4.1} are both $\B_\mm=\A_m$. The multiplication representation is faithful since the ring contains its unit, and the classes of the moments generate by theorem~\ref{11}. We can identify the cyclic vector explicitly. Both PBW determinants are units in $R$ by lemma~\ref{8}, so we have a regular vector $e$ and covector $e^\vee$ dual to the two distinguished PBW labels in \eqref{3.8}. They satisfy
\[
 \bra{K_T}e=1,\qquad e^\vee\ket{K_T}=1\qquad (|T|=n).
\]
Their projections to the fibre thus give the unit in either realization. Equivariant formality gives the ordinary ring on reduction. For the first moment this yields
\begin{equation}\label{6.4}
 h_1=C_1+\sum_{P=(x,y)}q^x s^y c_1(\QQ_P).
\end{equation}
The specialization of the second term at $q=s=1$ is the sum of the Pl\"ucker classes of the Grassmannian factors, ample by the closed embedding above. For each $j\le\delta/2$, the determinant of the map from $H^{2j}$ to $H^{2\delta-2j}$ given by the $(\delta-2j)$-th power of this term is a Laurent polynomial in $q,s$. It is nonzero at $q=s=1$ by hard Lefschetz~\cite{Voi}, hence nonzero over $\kk$. This specialization concerns only the cohomology determinants.

The primitive subspace in degree $2j$ has dimension $b_j-b_{j-1}$ and each primitive vector generates a chain of length $\delta+1-2j$. The moments minus their scalar values generate the positive-degree ideal. Its annihilator is the top degree by Poincar\'e duality, and the top degree is one-dimensional by connectedness. This proves the theorem.
\end{proof}

By corollary~\ref{12} the two lists of integral vectors have nonzero reductions here. Along a line $z_a=h v_a$ with the $v_a$ distinct the elementary divisors are $h^j$ with multiplicity $b_j$ for either list. Indeed $D_T^++D_T^-=\delta$ and the Betti numbers are symmetric. Dividing a nonvanishing integral column by its leading coefficient in \eqref{3.4} shows that the pole order of the monic right column on this line is $D_T^+$. For the dual row the order is $D_T^-$. The ordinary one-layer norms are units in this calculation.

\subsection{The product at equal weights}

Buryak describes the fixed component by commuting surjections between spaces of dimensions $\pi_{xy}$~\cite{Bur}. Composing from the framing space along any path gives the same quotient at $(x,y)$. Its kernel is $K_{xy}$, and conversely the inclusions of kernels induce all the surjections. Both operations work in families. To compare the product in~\cite{Bur} with \eqref{1.10}, put $F(j)=\prod_{i=1}^j(1-z^i)$. In half-degrees the class of the component gives
\[
 \frac{F(L)}{F(L-\pi_{00})}
 \prod_{x,y\ge0}
 \frac{F(\pi_{xy}-\pi_{x+1,y+1})}
 {F(\pi_{xy}-\pi_{x+1,y})F(\pi_{xy}-\pi_{x,y+1})}.
\]
Indeed, expanding each Gaussian binomial in \eqref{1.10} gives the horizontal and vertical differences in the denominator. Each diagonal difference starting at $(x,y)$ occurs in the numerator once off the main diagonal and twice on it, where the first product cancels one copy. We give a direct calculation using the quotient bundles in \eqref{6.4}.

At equal weights all origins may be chosen to be zero. The dimension of $K_{xy}$ is then $k_{xy}=L-\pi_{xy}$. Choose first the chain $K_{ii}$ of dimensions $k_{ii}$ in $\C^L$. At distance one, then two and so on from the main diagonal, choose independently, on its two sides,
\begin{equation}\label{6.5}
 K_{x-1,y}\subseteq K_{xy}\subseteq K_{x,y+1}\quad(x>y),\qquad
 K_{x,y-1}\subseteq K_{xy}\subseteq K_{x+1,y}\quad(y>x).
\end{equation}
The lower and upper spaces have already been chosen and are nested by the preceding step. At each stage the choices are relative Grassmannians of subspaces of the quotients in \eqref{6.5}. Their Schubert classes lift to polynomials in the tautological classes~\cite{AFul}, so the Poincar\'e polynomials multiply by Leray--Hirsch. The Grassmannian of $k$-planes in dimension $m$ contributes $\gb{m}{k}$ with degrees halved.

Indeed the diagonal flag contributes the first product in \eqref{1.10}. For $x>y$ the new space modulo $K_{x-1,y}$ has dimension $k_{xy}-k_{x-1,y}$ inside a quotient of dimension $k_{x,y+1}-k_{x-1,y}$. The other side follows by interchanging the coordinates. Thus \eqref{6.2} gives precisely $B_\pi(z)$ and theorem~\ref{13} proves theorem~\ref{2}.

\section{Layer order and explicit block formulas}

\subsection{A single box}

There is a direct order test in degree one, allowing repeated weights. Let $\lambda$ be an eigenvalue and $\nu_1\ge\cdots\ge\nu_L$ the lengths of its blocks padded with zeros. For an interval $[i,j]$ of layer indices put
\[
 a_\lambda(i,j)=\#\{i\le k\le j:U_k=\lambda\}
                  -\#\{i<k\le j:rU_k=\lambda\}.
\]

\begin{proposition}\label{14}
In degree one,
\begin{equation}\label{7.1}
 \sum_{i=1}^m\nu_i
 =\max_{i_1\le j_1<i_2\le j_2<\cdots<i_m\le j_m}
       \sum_{s=1}^m a_\lambda(i_s,j_s),\qquad 1\le m\le L .
\end{equation}
\end{proposition}
\begin{proof}
In the basis $p_{a,1}$ the diagonal of $H$ is $U_a$, and every entry strictly above the diagonal in column $a$ equals $(1-r)U_a$. Write $S_0$ for the matrix with ones immediately above the diagonal and zeros elsewhere. Then $(1-S_0)(x-H)$ is upper bidiagonal with entries $x-U_i$ on the diagonal and $rU_{i+1}-x$ immediately above. In its inverse the entry at $i\le j$ is
\[
 \frac{\prod_{i<k\le j}(x-rU_k)}{\prod_{i\le k\le j}(x-U_k)}.
\]
For increasing rows $i_s$ and columns $j_s$, the minor is zero if $i_s>j_s$ for some $s$, by triangularity. If $i_{s+1}\le j_s$, the first $s+1$ rows are proportional on the columns from $j_s$ onwards, again forcing zero. In the remaining case the minor is the product of the indicated diagonal entries of the submatrix. Its pole order at $\lambda$ is the sum on the right of \eqref{7.1}. The largest pole order of a minor of size $m$ is invariant under regular invertible row and column operations. In the local Smith form of the resolvent it is the sum of the $m$ largest block lengths, since a block of length $k$ contributes a single pole of order $k$ and $k-1$ unit entries. This gives the result.
\end{proof}

For $(1,1,r^{-1})$ the longest interval score at $\lambda=1$ is two. In the order $(1,r^{-1},1)$ it is one. Thus the phenomenon of \eqref{1.14} occurs already with one box when repetitions are allowed.

\subsection{A fibre with only two varying layers}

For two layers each excursion contributes a square-zero generator after reduction~\cite{Den}. Even when only two layers vary, an intervening layer can force a generator to act by zero. The following criterion counts the directions that survive.

Suppose the entire fibre is a single cube for $a<b$ with $e\ge1$ signs. Hold the other partitions fixed. For an index $c$ strictly between $a$ and $b$ in their group, compare the meetings of $c$ with $a$ and $b$ on flipping each sign. Mark a sign if at least one such $c$ changes which member of the pair it meets. A meeting with both or neither, constant over the cube, does not mark a sign. Write $p$ for the number of unmarked signs.

\begin{theorem}\label{15}
On this fibre the joint eigenspace has dimension $2^{e-p}$. The blocks of $H$ have lengths and multiplicities
\begin{equation}\label{7.2}
 p+1-2j,\qquad
 2^{e-p}\left(\binom pj-\binom p{j-1}\right),
 \qquad 0\le j\le\lfloor p/2\rfloor ,
\end{equation}
with $\binom p{-1}=0$. Every fibre of two labels is covered by this test. In that case the two labels give a single block precisely when the negative sign has the larger $D_T^+$ in \eqref{5.3}.
\end{theorem}

\begin{proof}
Every pair other than $a,b$ has zero complete excursions. Otherwise there would be a change involving another layer in the fibre. For an external colour $c$ in the group, $m_{ac}+m_{bc}$ and $m_{ca}+m_{cb}$ are constant on the cube. Indeed the formula \eqref{5.6} for each sum uses only the fixed $F_a+F_b$ and the two fixed origins, besides the data of $c$.

For a pair with neither strict inequality of origins a meeting is automatic. For strictly comparable origins the meeting indicator is the corresponding ordered multiplicity in \eqref{2.5}, since there is no excursion. Thus if either meeting with $c$ varies, both must vary, with $c$ strictly above both origins or strictly below both in coordinatewise order. The two indicators are then complementary. Moreover they depend on a single sign. To check this, suppose $c$ is strictly above both. A meeting with $a$ occurs if $B_a$ reaches or exceeds $B_c$ at some cut, since it starts below. At each cut the comparison is fixed or can hold precisely when its excursion sign is one. Thus a nonconstant indicator is the disjunction of some of the signs. For $b$ it is the disjunction of some complementary signs. These two disjunctions can be complementary functions on the full cube only if both involve just the same single sign. For $c$ strictly below both, interchange zeros and ones.

In \eqref{1.6} for $\J^+$ remove the common scalar factors, including $\Delta^{\eps^+}$ for $\Delta=z_b-z_a$. At a vertex the remaining factors imposed by $c$ depend on just the sign found above. If $c$ is outside the interval $a<c<b$, these factors are either absent or a choice of two differences equal up to sign modulo $\Delta$. If $a<c<b$, there is a factor at sign one and none at sign zero. Indeed when $c$ is above both, the ordered factor comes from $a,c$ as $B_a$ rises. When $c$ is below both, it comes from $c,b$ as $B_b$ falls.

Let $P_{i,0},P_{i,1}$ be the products for the two values of sign $i$. Each external colour is used in at most one such pair of products. There is a homogeneous polynomial $R_i$ with
\begin{equation}\label{7.3}
 P_{i,1}\equiv P_{i,0} R_i\pmod{\Delta},\qquad
 \deg R_i=\#\{c:a<c<b,\ c\text{ changes its meeting on sign }i\}.
\end{equation}
One can choose the product of the intervening factors with an overall sign. Consider the free submodule generated by the external products of the two columns on each sign
\begin{equation}\label{7.4}
 (P_{i,0}R_i,P_{i,1}),\qquad(\Delta P_{i,0},0).
\end{equation}
It equals the remaining module. Indeed at $(\Delta)$ the $P$ factors are units and each pair generates the congruence ring on one sign, giving \eqref{2.3} on taking products. At all other height-one primes $\Delta$ is invertible, and after removing the prescribed vertex factors these matrices have unit determinants. Intersection over height one proves equality.

The linear multiplier on a sign has difference of values equal up to sign to $\Delta$ times the nonzero sum of its transferred weights. In \eqref{7.4} the map from the first column to the second upon reduction has this sum times $\pm R_i(0)$ as coefficient. All diagonal entries vanish after subtraction of the scalar eigenvalue $C_1$. Thus each unmarked sign contributes a nonzero two-step nilpotent and every marked sign contributes zero. The same computation on $h_j-C_j$ gives independent combinations of all the surviving nilpotents by the Vandermonde argument in \eqref{4.3}. The joint eigenspace in either the module or its dual has dimension $2^{e-p}$, by taking tensor products of kernels or cokernels. The sum of the $p$ nonzero operators, after scaling the bases, is multiplication by the sum of the degree two generators on the cohomology of $(\mathbb P^1)^p$. Hard Lefschetz~\cite{Voi}, or the tensor product rule for $\mathfrak{sl}_2$, gives \eqref{7.2}.

Finally a two-label fibre must contain an edge. Otherwise $\B$ would be two independent copies of $S$, contradicting the connectedness in theorem~\ref{11}. For this edge the negative sign contributes one to $m_{ab}$ above the positive sign. Every intervening change adds one only to the positive side, while the other total contributions are constant. Thus $D_{-}^+-D_{+}^+=1-\deg R_1$ with $R_1$ denoting the polynomial in \eqref{7.3}. This proves the last assertion.
\end{proof}

Four labels illustrate the difference between the number of blocks and their sizes. At $(1,r^{-2},1)$ take
\[
 ((2),\emp,(3,2)),\quad ((3),\emp,(2,2)),\quad
 ((2,2),\emp,(3)),\quad ((3,2),\emp,(2)).
\]
\begin{figure}[tb]
\centering
\begin{tikzpicture}[font=\small]
 \begin{scope}[x=0.74cm,y=0.74cm,shift={(-5.6,0.45)}]
  \draw (0,2)--(3,2)--(3,1)--(2,1)--(2,0)--(0,0)--cycle;
  \draw (1,0)--(1,2) (2,1)--(2,2) (0,1)--(2,1);
  \node at (0.5,1.5) {$*$}; \node at (1.5,1.5) {$*$};
  \node at (2.5,1.5) {$E_1$};
  \node at (0.5,0.5) {$E_2$}; \node at (1.5,0.5) {$E_2$};
 \end{scope}
 \begin{scope}[x=1.08cm,y=0.58cm]
  \draw[->,thin] (-.40,-.42)--(5.6,-.42) node[right] {$k$};
  \draw[->,thin] (-.4,-.42)--(-.4,4.58);
  \foreach \i/\k in {0/3,1/2,2/1,3/0,4/{-1},5/{-2}}{
   \draw (\i,-.42)--++(0,-.09) node[below] {\scriptsize $\k$};
  }
  \foreach \j in {0,...,4}{
   \draw (-.4,\j)--++(-.05,0) node[left] {\scriptsize $\j$};
  }
  \draw[thick] (0,0)--(1,1)--(2,1)--(3,2)--(5,2);
  \draw[thick,dashed] (0,0)--(1,0)--(2,1)--(4,1)--(5,2);
  \draw[thick,densely dotted] (0,2)--(3,2)--(5,4);
  \node at (1.35,2.53) {$B_2$};
  \node at (1.1,1.47) {$B_3$};
  \node at (2.40,0.43) {$B_1$};
  \draw[thick] (3,2) circle[radius=0.11cm];
 \end{scope}
\end{tikzpicture}
\caption{The two transfers at weights $(1,r^{-2},1)$. The stars are sites in both layers one and three. For the first tuple both $E_1$ and $E_2$ are in layer three. The heights on the right are read in decreasing order of $k$. Only the second excursion reaches the height of the empty middle layer, at the circled cut $k=0$.}
\label{fig:1}
\end{figure}

The origin of the middle layer is $(2,2)$, absent from the translated positions. The two other layers share the first two boxes of row one and can independently exchange the last box of that row and the two boxes of row two. The empty middle layer meets precisely the layer carrying row two, by \eqref{2.2}. Figure~\ref{fig:1} shows the two excursions for the first tuple. Thus one sign is marked, and the two blocks have lengths $2,2$. Moving the middle weight to either end leaves both signs unmarked and gives lengths $3,1$.

\section{The largest Jordan block}

The cohomology of the whole variety bounds the nilpotence index for every choice of supports. We first give the exact bound in an order satisfying \eqref{4.9}.

\begin{theorem}\label{16}
For a fixed fibre choose a compatible order and put $d=\max_{T\in\T}D_T^+$ in that order. In every order the largest block of $H$ on the fibre has length at most $d+1$. This length occurs in a compatible order and its reverse. It occurs in every order if for each strictly comparable pair the presence of a meeting is constant throughout the fibre.
\end{theorem}
\begin{proof}
By \eqref{5.2} and \eqref{5.3}, $2d$ is the highest nonzero ordinary cohomology degree of $Y$. The operator $H-C_1$ acts by the degree two class
\begin{equation}\label{8.1}
 \omega=\sum_{g,P=(x,y)}\tau_g q^x s^y c_1(\QQ_{g,P}).
\end{equation}
Thus $\omega^{d+1}=0$ in the ordinary ring, giving the bound on every module.

For a single group omit the common nonzero scalar. Under the compatible cocharacter every point has a limit at zero. The repelling cells lie over the affine origin and have dimensions $D_T^+$. Their union is the projective core of this semiprojective variety~\cite{HRVQ}. The closure of a cell of dimension $d$ is projective of that dimension. On it the line bundle $\bigotimes_P\det\QQ_{g,P}$ is ample by the Grassmannian embedding over the origin. The pairing of the $d$-th power of \eqref{8.1} without the scalar with this cycle is a Laurent polynomial in $q,s$ nonzero at $q=s=1$, by positivity of the projective degree. Thus $\omega^d\ne0$ for independent $q,s$. With several groups, $d$ is the sum of their respective highest half-degrees. In the power of the sum only the product of their top powers survives, with a nonzero multinomial coefficient and nonzero scalars.

In the compatible order the dual module is the ordinary ring, so $\omega^d$ acts nontrivially. In the reverse order the same holds for the original module. Under the last hypothesis of the theorem every extra divisibility for one pair is imposed on the entire fibre or is absent. By intersection over the difference primes, $\J^+$ is the product of $\B$ by the corresponding scalar differences. Multiplying by their product is a module isomorphism, up to a shift of degree. The conclusion follows.
\end{proof}

The theorem gives a finite maximization in every degree of a compatible order. We now eliminate the partitions from the maximum for large degrees. Suppose there is a single group with fixed origins. For $L=1$ every block has length one, so we now assume $L\ge2$. Use $A_i=l_i-d_i$ and define
\begin{align}
 \rho_i&=(L+1-2i)/2,\qquad
 K=\tfrac12\sum_{a<b}(|l_a-l_b|+|d_a-d_b|),\notag\\
 M(n)&=\max\left\{\rho\cdot\cc:\cc\in\Z^L,\quad
       \sum_i c_i=\sum_i A_i,\quad
       \sum_i c_i^2\le 2n+\sum_i A_i^2\right\}.
 \label{8.2}
\end{align}
In \eqref{8.2} the entries $c_i$ will encode occupancies of the marks. They are independent of the exponents of the cocharacter used in section~5.

Write $\alpha$ for the decreasing rearrangement of $(A_1,\ldots,A_L)$. For decreasing lists of the same sum write $\cc\succeq\alpha$ if $\sum_{i=1}^j c_i\ge\sum_{i=1}^j\alpha_i$ for all $j$. Two versions of the lattice maximum will be useful.

For $L=2$ the single-pair maximum is computed in~\cite{Den}. For arbitrary $L$ we must realize the bounds for all pairs simultaneously and attain the prescribed degree $n$.

\begin{theorem}\label{17}
Under \eqref{1.13} the largest Jordan block in degree $n$ has length
\begin{equation}\label{8.3}
 1+\max_{\substack{c_1\ge\cdots\ge c_L,\ c_i\in\Z\\
              \cc\succeq\alpha,\
       \sum_i c_i^2\le 2n+\sum_i\alpha_i^2}}
       \sum_i\rho_i(c_i-\alpha_i).
\end{equation}
\end{theorem}

For general origins the endpoint costs in \eqref{8.2} can depend on both coordinates. The next assertion concerns the maximum over all fibres in a degree. Individual fibres can still depend on the order.

\begin{theorem}\label{18}
For a fixed list of origins on one lattice and every sufficiently large $n$ the largest Jordan block in degree $n$ in any order has length
\begin{equation}\label{8.4}
 1+M(n)-K=\sqrt{L(L^2-1)n/6}+O_{\oo}(1).
\end{equation}
For weights $1,r,\ldots,r^{L-1}$ the list $A$ is zero and $K=L(L^2-1)/6$. Thus in high degrees the maximum is smaller than the equal-weight maximum by exactly $L(L^2-1)/6$.
\end{theorem}

\subsection{Occupancies and the exact projective maximum}

Take a truncation $[-N,\infty)$ below all changes of the tails. Write $m(k)$ for the total occupancy at site $k$ and $k_{ab}$ for the number of sites occupied by precisely one of $a,b$ among that pair. Put $N+c_i=\#\{k\ge-N:m(k)\ge i\}$. Then $\cc$ is decreasing and has the sum in \eqref{8.2}. Pack the occupancies from $-N$ to the right in decreasing order. The change in the occupied sum from the vacuum to this packed list, and the total number of pair steps, are
\begin{align}
 n_0(\cc)&=\tfrac12\left(\sum_i c_i^2-\sum_i A_i^2\right)\le n,\notag\\
 \tfrac12\sum_{a<b} k_{ab}
 &=\tfrac12\sum_k m(k)(L-m(k))
 =\tfrac12\sum_{i<j}(c_i-c_j)=\rho\cdot\cc .
 \label{8.5}
\end{align}
Indeed each level set $\{m\ge i\}$ is packed into the initial interval ending just before $c_i$, minimizing its sum of sites. The pair identity counts pairs of levels separated by an occupancy. If a pair meets, its initial and final runs cost at least $|d_a-d_b|+|l_a-l_b|$ steps. Each complete excursion costs at least two further steps. In a compatible order $D_T^+$ counts negative complete excursions by \eqref{2.5}. Thus
\begin{equation}\label{8.6}
 D_T^+\le M(n)\quad\text{in a compatible order},\qquad
 D_T^+\le M(n)-K\quad\text{if every pair meets}.
\end{equation}

Under \eqref{1.13} the two endpoint differences for every pair have opposite signs or one is zero. Thus every pair meets, and its two end runs cost at least $|A_a-A_b|$ steps. In this case \eqref{6.2} and lemma~\ref{5} count \emph{all} complete excursions in $\delta$. Hence
\begin{equation}\label{8.7}
 \delta\le\frac12\sum_{a<b}(k_{ab}-|A_a-A_b|)=\rho\cdot(\cc-\alpha).
\end{equation}
The feasible lists also satisfy $\cc\succeq\alpha$. Indeed the columns of the zero-one incidence matrix of occupied sites have sums $m(k)$ and its rows have sums $N+A_i$. By the Gale--Ryser criterion~\cite{Gale,GaleRR}, the row sums can be realized exactly when
\[
 \sum_{i\le j}(N+\alpha_i)\le\sum_k\min(j,m(k))
 =\sum_{i\le j}(N+c_i)\qquad (1\le j\le L),
\]
with equality at $L$.

For any feasible occupancy list the bound can be attained simultaneously for all pairs. Among all assignments of colours with those occupancies and with $N+A_i$ marks per colour, minimize the sum of $B_i(k)^2$ over colours and cuts in the finite interval of interest. Such assignments give ordinary partitions, since sorting the distinct sites of each colour in decreasing order and adjoining the vacuum tail recovers nonnegative decreasing row lengths. In a fixed pair one may reassign the colours of its singly occupied sites, preserving their two totals. This keeps $B_a+B_b$ fixed at every cut. The minimum of the squared difference at each step is attained by moving directly to zero, making two-step excursions as long as possible and moving directly from zero to the prescribed end. Indeed at step $j$ of a walk of length $k_{ab}$ the absolute height is bounded below by
\[
 |d_a-d_b|-j,\qquad |l_a-l_b|-(k_{ab}-j)
\]
and by the least nonnegative integer of the required parity. The described walk attains their maximum throughout, because the endpoints straddle zero. It uses exactly the prescribed numbers of both signs. Between successive singly occupied sites the difference is unchanged. If a pair fails to attain the bound in \eqref{8.7}, this reassignment reduces the total sum of squares strictly, since the other colours and the pair sum are fixed. This proves simultaneous attainment.

Choose a maximizing $\cc$ in \eqref{8.3} and take $N$ so large that all $N+c_i$ are positive. The packed occupancies are feasible by the preceding criterion. If $n_0(\cc)<n$, move one mark from the largest occupied site to the right by $n-n_0(\cc)$. The new site was vacant and the colour totals are unchanged. All changes in the size are accounted for by the sum of the occupied sites. If the original last occupancy was $m$, the sum $\sum_k m(k)(L-m(k))$ increases by $2(m-1)$. Minimizing the squared heights at these new occupancies now gives size exactly $n$ and attains at least the proposed maximum. It is already an upper bound. Since the largest block on the chosen fibre has length $\delta+1$, this proves theorem~\ref{17}.

For $L=1$ the only block on each fibre has length one. For $L\ge2$ and $\alpha=0$ a decreasing list of sum zero automatically dominates it. Sorting the entries can only increase their pairing with $\rho$, which gives \eqref{1.12}. The upper asymptotic bound follows by Cauchy--Schwarz from $\sum_i\rho_i^2=L(L^2-1)/12$. For the lower bound take a nonnegative integer multiple of $2\rho$ with norm as close to $\sqrt{2n}$ as possible from below. The error in the pairing is bounded in terms of $L$ alone. For $L=2$ the list is $(c,-c)$ with $c^2\le n$. This proves corollary~\ref{3}.

\subsection{An extremal fibre in every order}

We now drop \eqref{1.13}. We use two estimates uniform when $\rho\cdot\cc\ge M(n)-K$ and $\cc$ satisfies \eqref{8.2}. Put $\bar A=L^{-1}\sum_i A_i$ and $R_n^2=2n+\sum_i(A_i-\bar A)^2$. The continuous maximum is $\|\rho\|R_n$. Rounding the entries of
$\bar A\mathbf 1+(R_n-C)\rho/\|\rho\|$ with the sum fixed incurs a bounded error. For a sufficiently large fixed $C$ the rounded vector lies in the ball for all large $n$. Thus $M(n)=\|\rho\|R_n+O_L(1)$ and
\begin{equation}\label{8.8}
 \left\|\cc-\bar A\mathbf 1-R_n\rho/\|\rho\|\right\|=O_{\oo}(n^{1/4}),
 \qquad n-n_0(\cc)=O_{\oo}(\sqrt n).
\end{equation}
The first bound follows by squaring the distance and the second by projecting onto $\rho$. In particular each gap $c_i-c_{i+1}$ is asymptotic to $R_n/\|\rho\|$.

We next construct an extremal fibre with a common cut for all colours.

Use a maximizing decreasing $\cc$ in \eqref{8.2} and its packed occupancies. The highest occupied site has occupancy one for large $n$. Move it to the right by $n-n_0(\cc)$, preserving the positive occupancies in reading order. Start with a compatible ordering of the colours. We assign colours from the high sites down, ignoring empty sites. There are long initial and terminal runs of occupancies $1$ and $L-1$ respectively, by \eqref{8.8}. When $L=2$ reserve disjoint ends of the same run.

At the high end start the heights at $d_i$. Choose one of the lowest heights at each site of occupancy one, breaking ties in favour of the later index. Stop on first reaching equal heights, after $\sum_i(\max d_j-d_i)$ steps. At the low end work backwards from the required heights $N+l_i$ at the cut $-N$. First ignore the full tail, whose steps lower all heights by the same amount. Going backwards through a site of occupancy $L-1$ decreases all heights by one except that of the missing colour. Up to a common shift this raises the missing colour by one. Choose a lowest colour to miss, with the same tie rule, until all are equal, after $\sum_i(\max l_j-l_i)$ sites.

In the intervening sites work forwards, at each site of occupancy $m$ raising the $m$ lowest colours with ties again favouring later indices. Inductively the spread is at most one, with the higher colours forming a suffix. Indeed a step either selects a suffix of the lower colours or fills them all and selects a suffix of the higher ones. The total number of increments between the equal-height ends is a multiple of $L$ by the prescribed sum in \eqref{8.2}. Thus this assignment ends at exactly the required common height. The colours have their prescribed totals and give partitions as in lemma~\ref{4}. Their size is $n$ by the occupied sum.

Each pair moves directly to equality in the initial part, apart from possible two-step negative excursions after it first reaches equality. The same description holds backwards at the other end since the missing colour is raised up to a common shift. In the middle the difference for $a<b$ is always $0$ or $-1$. Thus the total number of negative complete excursions is exactly $M(n)-K$. At a common cut all heights are equal. By lemma~\ref{4} this holds throughout the fibre. The last assertion of theorem~\ref{16} transfers the lower bound to every order.

\subsection{The upper bound for general origins}

By theorem~\ref{16} it suffices to consider a compatible order. Suppose $D_T^+\ge M(n)-K$. For each pair count as exceptional its steps outside negative excursions of exactly two steps. The total number of exceptional pair steps is at most
\begin{equation}\label{8.9}
 2\sum_{a<b}\big(k_{ab}-2e_-(a,b)\big)
   =4(\rho\cdot\cc-D_T^+)\le4K.
\end{equation}
Indeed a negative excursion of length $j\ge4$ uses $j\le2(j-2)$ steps, and every step of the other parts of the walk is charged in full.

There must be a long interval of consecutive sites of occupancy one, even before packing. In the middle half of $[c_2,c_1)$, a site of occupancy zero is a hole in the actual first level relative to its packed interval. One of occupancy at least two is an excess site in the actual second level. Each costs at least $(c_1-c_2)/4$ in the sum of displacements of these levels. This follows by matching holes below each $c_i$ with excess sites at or above $c_i$. The total cost over the levels is $n-n_0(\cc)$. By \eqref{8.8} there are only boundedly many defects in this interval of length tending to infinity. Removing also all sites charged in \eqref{8.9} leaves $L$ consecutive singleton sites with no exceptional pair step, for large $n$.

Just before each such step the selected colour has height equal to or one below each of the other heights. Indeed its step in each pair either opens a two-step excursion from zero or closes it from one below the other colour. The spread is at most one. The sum of heights at these $L$ consecutive cuts goes up by one at a time. At one cut it is divisible by $L$, so every height is equal there. All pairs meet and \eqref{8.6} gives the upper bound. This proves \eqref{8.4} since $\|\rho\|^2=L(L^2-1)/12$. For the last assertion of theorem~\ref{18} use $o_a=(1-a,1-a)$ and compare with the same formula for coincident origins.

\subsection{Three geometric weights}

The large degree qualification can be removed for three geometric layers with a correction in low degrees.

\begin{corollary}\label{19}
For three layers of weights $1,r,r^2$ in any order the largest block length in degree $n$ is
\begin{equation}\label{8.10}
 1+\max\{0,\lfloor\sqrt n\rfloor-1,\lfloor2\sqrt n\rfloor-4\}.
\end{equation}
In particular the eventual formula holds from $n=7$ onwards and fails at $n=6$.
\end{corollary}
\begin{proof}
In the compatible order use the heights $B_1,B_2,B_3$ with initial values $0,-1,-2$. For a pair $i<j$ put $s_{ij}=k_{ij}/2$ and $w_{ij}=s_{ij}-e_-(i,j)$. The difference $y_{ij}=B_i-B_j$ starts and ends at $j-i$. Call a pair active if this difference ever becomes negative. There are $s_{ij}$ down steps, and $w_{ij}$ counts those starting at levels other than zero. In particular
\[
 w_{ij}\ge \max_k\varphi(y_{ij}(k))-\min_k\varphi(y_{ij}(k)),
 \qquad \varphi(y)=y+\one_{\{y<0\}},
\]
because $\varphi$ suppresses just the steps across $0,-1$ in a closed walk. An active pair therefore costs at least $j-i$.

If at most one pair is active then $D_T^+\le\max(0,\lfloor\sqrt n\rfloor-1)$. Indeed $s_{ij}^2\le|\lambda^i|+|\lambda^j|$ follows by packing just these two colours, with charges zero and list $(s_{ij},-s_{ij})$ in \eqref{8.5}. If at least two are active, we claim $\sum w_{ij}\ge4$. For three active pairs this is immediate. If the two adjacent pairs are active and the outer pair is inactive, let $g=s_{13}=w_{13}$. At a cut with $y_{12}<0$ we have $y_{13}\ge 2-g$ by the $g$ down steps, whence $y_{23}=y_{13}-y_{12}\ge3-g$. Thus $w_{23}\ge3-g$ by its activity and $w_{12}\ge1$. If the outer pair and one adjacent pair are active, their costs already total at least three. A zero cost for the inactive pair forces its difference to be constantly one. Then $y_{13}<0$ forces the active adjacent difference to be at most $-2$, raising its cost to at least two. This proves the claim.

Now $M(n)=\lfloor2\sqrt n\rfloor$ by Cauchy--Schwarz and the lists $(v,0,-v)$ when the floor is $2v$, $(v,1,-v-1)$ when it is $2v+1$. For the latter list $n\ge v^2+v+1$. This gives the upper bound by \eqref{8.5} and theorem~\ref{16}. For $n=4,\ldots,8$ use $(\emp,(n-2,2),\emp)$. At cut zero $B_2>B_1$, and the third colour is empty throughout the fibre since its origin is absent. It never meets either other colour. Theorem~\ref{16} gives length at least two in every order.

For $n\ge9$ the two outer occupancy runs of the displayed maximizing lists have lengths at least three, except for $v=3$ in the odd case. Thus the construction in section~8.2 applies with three sites at each end. In the exceptional case the occupancies in descending order, omitting the full tail, are $1,1,2,2,2,2,2$. Use the colours
\[
 3,\quad 3,\quad 23,\quad 12,\quad 13,\quad 12,\quad 12 ,
\]
where two digits denote a double site. The heights after the fourth site are $(1,1,1)$. Each colour occurs four times and the three pairs give seven steps in total after division by two in \eqref{8.5}, with three negative excursions. Shifting the highest occupied site to the right by $n-13$ fills the unused size. This proves the lower bound, including the exceptional case.
\end{proof}

\section{Laurent integrality in the current bases}

The poles in an individual inverse PBW matrix need not be poles of the coefficients in \eqref{3.6}. We give the full Laurent statement, including the deformation parameters. Write $\ell_i(D)$ for the number of parts of $D^i$ and $n_B=\sum_{a\in B}|\la^a|$ for a subset of layers of $T$.

Polynomiality in the momentum for a two-factor additive basis was established in~\cite{AFLT}. Here we work with the multiplicative current bases \eqref{3.3} at arbitrary level. In addition to regularity in the spectral variables we need control of the inverse change of basis over the integer Laurent ring in $q,t$.

\begin{theorem}\label{20}
For generic parameters the two coefficient systems satisfy
\begin{equation}\label{9.1}
 \alpha^-_{T,D}=r^{-\sum_i(i-1)|D^i|}\alpha^+_{T,D},\qquad
 \alpha^\pm_{T,D}\in\Z[q^{\pm1},t^{\pm1},u_1^{\pm1},\ldots,u_L^{\pm1}].
\end{equation}
Every spectral monomial $\prod_a u_a^{e_a}$ occurring in them satisfies, for every subset $B$ of size $b$,
\begin{align}
 \sum_a e_a&=n-\sum_i i\ell_i(D),\notag\\
 \sum_{a\in B}e_a&\le bn-(b-1)n_B-\sum_i\min(i,b)\ell_i(D).
 \label{9.2}
\end{align}
\end{theorem}

The inequalities in \eqref{9.2} give upper bounds for subsets of layers. They do not assert that every allowed monomial occurs. The coefficients in \eqref{9.1} can be specialized even at a zero of the PBW determinant, where the specialized list can be linearly dependent.

\subsection{Adjoints and the modified alphabets}

Use the product Macdonald bilinear form in the $p_{a,k}$, so the adjoint of $p_{a,k}$ is $k(1-q^k)\partial_{a,k}/(1-t^k)$. Set
\begin{equation}\label{9.3}
 y_{a,k}=p_{a,k}-(1-r^k)\sum_{b>a} r^{(b-a-1)k}p_{b,k}.
\end{equation}
Then $p_{a,k}=y_{a,k}+(1-r^k)\sum_{b>a}y_{b,k}$, and $\partial/\partial y_{a,k}=\partial_{a,k}+(1-r^k)\sum_{b<a}\partial_{b,k}$. Directly from \eqref{1.1}, $V_a(x)^\dagger$ is the vertex with the order reversed in the $y$ variables and with argument $t/x$. In \eqref{3.3} the adjoint of a normally ordered product is again normally ordered, with the arguments in reverse order. Thus
\begin{equation}\label{9.4}
 (X^{(i)}_k)^\dagger=(t r^{i-1})^k X^{(i),\mathrm{rev}}_{-k}
\end{equation}
in those variables. The adjoint column of $\bra{K_T}$ is a multiple of the reversed integral column. By \eqref{3.8} the multiple is $t^n$. Comparing the other PBW coefficients and using lemma~\ref{7} gives the first identity in \eqref{9.1}.

First invert all nonzero scalars in $\Z[q^{\pm1},t^{\pm1}]$. At each tuple of nonzero weights choose a compatible order. There the right PBW determinant is a unit by lemma~\ref{8}, and the integral columns are regular by corollary~\ref{10}. Since the PBW coefficients are unchanged under simultaneous permutation, there is no pole on any spectral divisor.

To handle the remaining primes, introduce the alphabet substitution
\[
 \phi(p_{a,k})=p_{a,k}/(1-t^k).
\]
We take coordinates after $\phi$ in products of integral Schur bases. The right PBW columns in these coordinates have Laurent polynomial entries over $\Z$. In the creation exponential the coefficient $(1-s^k)/(1-t^k)$ becomes $-s^k$, and the translation of $p_{a,k}$ is by $(q^k-1)(1-t^k)x^{-k}$. The former gives products of complete generating series on scaled alphabets and their inverses. The latter adds a signed sum of one-letter alphabets. Both operations have integral coefficients by the addition and subtraction identities for symmetric functions~\cite{Mac}. The same applies with the scaled arguments in \eqref{3.3}. For the adjoint PBW columns the extra change \eqref{9.3} commutes with $\phi$ and is integral with integral inverse by the same reasoning.

Both modified PBW determinants are units at every prime of $\Z[q^{\pm1},t^{\pm1}]$ with spectral parameters independent. Indeed the Gram determinant of the basis before applying $\phi$, namely the products of $\phi^{-1}$ of Schur functions, equals
\begin{equation}\label{9.5}
 \prod_{|T|=n}\prod_{a=1}^L\prod_{k\text{ a part of }\la^a}
                 (1-t^k)(1-q^k).
\end{equation}
Use the Hall orthonormality of Schur functions and compute the ratio in the power sums, where each part contributes $(1-t^k)^2(1-q^k)/(1-t^k)$. The Kac determinant of the two PBW lists~\cite{FOS,KacO} has, apart from spectral binomials and signed Laurent monomials, the factor
\[
 \prod_{|T|=n}\prod_{a=1}^L\prod_{j\ge1}
     \prod_{k=1}^{m_j(\la^a)}(1-q^k)(1-s^k),
\]
where $m_j$ is the multiplicity of part $j$. This is \eqref{9.5} up to a unit. For fixed $a,k$ the multiplicity on either side is $\sum_{j\ge1}P_L(n-jk)$, counting parts of size $k$ by their multiplicity or counting sizes $j$ of multiplicity at least $k$. Divide by the Gram determinant. The remaining spectral binomials have unit content at every prime under consideration, and the two modified determinants are integral. This proves the assertion.

\subsection{Regularity of the modified integral columns}

The next argument for primes independent of the spectral parameters is also used in~\cite{Den} to determine the least denominator in modified Schur coordinates. We include it here to make the passage to PBW coordinates explicit. The additional input for that passage is the unit determinant calculation in section~9.1. Put
\begin{equation}\label{9.6}
 B_T=\left(\prod_a c_{\la^a}\right)\phi(G_T).
\end{equation}
By \eqref{3.5} the factor $\xi_T^+$ in \eqref{3.4}, after including $\prod_i\gamma^{(1-i)|\la^i|}$ from the leading Heisenberg product, is a signed Laurent monomial in $q,t,\uu$. Its spectral part is
\begin{equation}\label{9.7}
 \prod_i u_i^{(i-L)|\la^i|+\sum_{j\le i}|\la^j|}.
\end{equation}
Indeed the factor $\gamma^{(i-1)|\lambda^i|}$ in $\xi_T^+$ cancels $\gamma^{(1-i)|\lambda^i|}$ from the substitution. Thus no half-powers remain. The remaining factors in \eqref{3.4} apart from the $c_{\la^a}$ are Laurent polynomials. It suffices to prove regularity of $B_T$ at primes involving no spectral parameter.

The component of $B_T$ in the original layer sizes is integral by the ordinary modified integral form theorem~\cite{Mac,Knop,HHL}. In the convention for the modified Macdonald polynomials this uses
\[
 c_\lambda P_\lambda[X/(1-t);q,t]
     =t^{n(\lambda)}\widetilde H_\lambda[X;q,t^{-1}],
\]
where the brackets denote plethystic substitution. Suppose a regular linear combination of the moments in the modified basis has eigenvalue on $T$ distinct modulo the prime from those of all labels of strictly lower layer degrees in the tail order. Its restriction to these lower degrees minus that eigenvalue then has unit determinant, computed over the fraction field. The lower components are obtained from the leading component by solving the eigenvector equation with this invertible matrix. The following cases justify this argument.

At a prime integer $p$ the scalar $(1-q)(1-s)$ is a unit in the localization. The modified $H$ is regular by the alphabet operations above, and $H$ itself separates all labels, since the spectral parameters are independent and the box monomials in each layer have coefficient one. In characteristic zero, when $q,t,r$ all have infinite multiplicative order modulo the divisor, \eqref{3.2} gives regular moments. The scalar multiplying the box moment there is $-(1-q^j)(1-s^j)(1-r^j)$. The first $n$ moments separate distinct layer sizes by Newton's identities and independence of the spectral parameters. A linear combination avoiding finitely many hyperplanes suffices.

If $r$ has finite order $l$ while $q,t$ have infinite order, $q$ remains transcendental over the cyclotomic field. In one layer the coefficient of $q^k$ after collecting the weights $q^{j-i}r^{1-i}$ is a geometric sum over the rows in \eqref{2.1} with origin zero. The lower endpoint is fixed. Equality of the sums determines the upper endpoint exactly at $l=1$ and modulo $l$ otherwise. These endpoints start at zero and increase by zero or one at successive cuts. Thus even their residues determine the diagram. If $q=1$ or $t=1$ the first moment records all row or column lengths respectively, with the other parameter independent. The modified $H$ stays regular because every nonconstant contribution to the constant term contains a translation factor $(q^k-1)(1-t^k)$ cancelling its denominator. This handles these cases as well.

At a nontrivial root of unity of $q$ or $t$ use addition instead. For $v$ an addable box write $A_v(T)$ for its coefficient under $U$ in section~3. In monic coordinates one has
\begin{equation}\label{9.8}
 G_{T+v}=\frac1{A_v(T)}
    \prod_{\substack{v'\text{ addable to }T\\ v'\ne v}}
       \frac{H-C_1(T;\uu)-w_{v'}}{w_v-w_{v'}}\ U G_T ,
\end{equation}
where $C_1(T;\uu)$ in this formula denotes the sum of the current generic box weights. This is interpolation on the additions. At a nontrivial root in $q$ the addable weights in one layer are distinct because their rows are distinct. Fill the layer by columns from left to right, each from top to bottom. When adding $(i,j)$ the earlier rows have length $j$. The ordinary part of $A_v(T)$ is
\[
 \prod_{h<i}\frac{(1-q t^{i-h-1})(1-t^{i-h+1})}
                 {(1-q t^{i-h})(1-t^{i-h})},
\]
a unit. The other layers have independent spectral scales. This gives regularity inductively even before multiplying by the hooks, and $\phi$ is regular here.

At a nontrivial root in $t$ the addable columns are distinct. Fill the rows from top to bottom, each from left to right. Use \eqref{9.8} on \eqref{9.6}, so that $\phi(U)=U/(1-t)$. For the ordinary addition coefficient $\psi_\lambda(i,j)$ the new factor is
\begin{equation}\label{9.9}
 \frac{c_{\lambda+(i,j)}}{(1-t)c_\lambda\psi_\lambda(i,j)}
 =\prod_{h<i}\frac{1-q^{\lambda_h-j+1}t^{i-h}}
                     {1-q^{\lambda_h-j+1}t^{i-h-1}}
   \prod_{k<j}\frac{1-q^{j-k}t}{1-q^{j-1-k}t}.
\end{equation}
Cancel the factors in the column of the new box against the Pieri coefficient, then use the absence of lower rows for the row factors. The denominators are units, including $1-t$ at $k=j-1$. This proves the last case. It follows from \eqref{9.5}--\eqref{9.7} that the right PBW coefficients are integral at every remaining prime. Unique factorization and \eqref{9.4} prove \eqref{9.1}.

For comparison, let $D_T$ be the product of spectral binomials with the pole orders $e_-$ obtained in section~4. Then $D_T B_T$ is integral in modified Schur coordinates. The spectral factors are necessary since $\phi$ is invertible over $\Q(q,t)$, and evaluating the leading component of $\phi(G_T)$ at one letter $1$ in each alphabet gives $\prod_a \big(t^{n(\la^a)}/c_{\la^a}\big)$ by principal specialization~\cite{Mac}. This recovers the least denominator $D_T\prod_a c_{\la^a}$ of~\cite{Den}. The subset bounds for the current coefficients require a separate scaling argument.

\subsection{Bounds on the spectral exponents}

The simultaneous rescaling of all $u_i$ gives the equality in \eqref{9.2}, since \eqref{9.7} has total degree $n$ and $X^{(i)}_k$ has degree $i$. By lemma~\ref{7} place the layers in $B$ first. Replace their weights by $x u_i$ and take $x$ to infinity at generic parameters. Each monic column remains bounded. To check this, solve the triangular equations in the product Macdonald basis. Contributions of order $x$ can only come from the Hamiltonian on the first $b$ layers, acting trivially on the remaining factors. If a lower label differs in the first $b$ partitions, the diagonal difference has order $x$. If it agrees there, the total degree in the first $b$ layers has remained unchanged. It cannot have increased at any intermediate transfer and then decreased. At that total degree the terms of order $x$ transfer only within the first group. Starting from $T$, no strict transfer within those layers can return to their original tail sizes. Hence in the equation for such a label all off-diagonal contributions of order $x$ have zero source coefficient. The remaining diagonal difference is nonzero of order one. Induction proves boundedness.

The power contributed by \eqref{9.7} is $(b+1-L)n_B$. The cross factors in \eqref{3.4} contribute $(L-b)n_B+b(n-n_B)$. Thus the integral column grows at most as $x^{bn-(b-1)n_B}$. A right or left PBW vector of label $D$ grows at most as $x^{\sum_i\min(i,b)\ell_i(D)}$. After dividing each by its bound the two lists have invertible limits. Indeed the total upper exponent for the two determinants is
\[
 2\sum_{i=1}^L\min(i,b)\sum_{j,k\ge1}P_L(n-jk)
 =b(2L-b+1)\sum_{j,k\ge1}P_L(n-jk).
\]
This is the actual degree of the Kac determinant~\cite{FOS}. For each $j,k$ its spectral part contains the square of $\prod u_a$ and two factors per unordered pair, all to the power $P_L(n-jk)$. Scaling a group of size $b$ contributes $2b+2\binom b2+2b(L-b)$ before that power. Comparing the integral column with the rescaled right basis now proves \eqref{9.2} for generic $u_i$, hence for each monomial. This proves theorem~\ref{20}.

\section{Conclusion}

For algebraically independent $q,t$ and nonzero spectral weights, the joint generalized eigenspace and its dual are the reductions of $\J^-$ and $\J^+$, respectively. The congruences on a single cube describe the exchange of boxes between two layers. An ordered meeting can impose an additional factor even on a vertex. Imposing these conditions for all pairs accounts for the dependence of the nilpotent action on the layer order.

Under \eqref{1.13} both supports coincide with the projective variety of graded quotients. The identification of $H-C_1$ with the Lefschetz class \eqref{6.4} turns its Betti numbers into block lengths. At equal weights this uses Buryak's product~\cite{Bur}. For general origins the two supports can differ, and the ranks in \eqref{1.9} determine the blocks. On one lattice the maximum is given by \eqref{8.3} in every degree under \eqref{1.13}. For arbitrary fixed origins on that lattice, \eqref{8.4} holds for every order in all sufficiently large degrees.

The product \eqref{3.7} extracts all PBW coefficients involving only modes of absolute index one and settles the two normalization identities of~\cite{FOS}. The Laurent integrality and subset bounds of theorem~\ref{20} apply to all PBW labels. Specializing these coefficients preserves the expansion identities even when some PBW vectors become dependent. If $q,t$ satisfy a multiplicative relation, distinct translated sites can coincide and the description of the spectral fibres must be reconsidered~\cite{Slope}.

\end{document}